\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt,headsep=12pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage[final]{microtype}
\usepackage{xcolor,fancyhdr,booktabs}
\definecolor{deep}{HTML}{1A405B}
\usepackage[colorlinks=true,linkcolor=deep,citecolor=deep,urlcolor=deep,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Explicit and asymptotic bounds for torsion on elliptic curves over number fields},pdfsubject={11G05, 11G50, 11G18, 14G40},pdfkeywords={elliptic curves, torsion subgroups, local heights, modular curves, spectral heights}}
\usepackage[capitalise]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ind}{\mathbf 1}

\newcommand{\Gal}{\operatorname{Gal}}

\theoremstyle{definition}

\crefname{inputthm}{Arithmetic Input}{Arithmetic Inputs}
\Crefname{inputthm}{Arithmetic Input}{Arithmetic Inputs}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\tor}{\mathrm{tors}}
\newcommand{\fin}{\mathrm{fin}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\cA}{\mathcal A}

\newcommand{\dee}{\mathrm d}
\newcommand{\ee}{\mathrm e}
\renewcommand{\subsectionmark}[1]{}

\allowdisplaybreaks[1]
\newcommand{\cO}{\mathcal O}
\newcommand{\CP}{\mathbb C_p}

\newcommand{\dd}{\mathfrak D}

\newcommand{\cL}{\mathcal L}
\newcommand{\cJ}{\mathcal J}

\newcommand{\cB}{\mathcal B}
\newcommand{\cE}{\mathcal E}
\newcommand{\cX}{\mathcal X}
\newcommand{\hhex}{h_{\mathrm{hex}}}
\newcommand{\hfin}{h_{\fin}}
\newcommand{\hinf}{h_\infty}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Hom}{\operatorname{Hom}}

\usepackage{needspace}
\usepackage{etoolbox}
\pretocmd{\section}{\Needspace{7\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\begin{document}

\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Explicit and asymptotic bounds for torsion\\[3pt] on elliptic curves over number fields\par}
\end{center}
\begin{abstract}
Let \(T(d)\) be the maximum of \(\#E(K)_{\mathrm{tors}}\) over elliptic curves over number fields of degree \(d\). For curves with integral \(j\)-invariant we prove that the limit superior of this maximum divided by \(d\log d\) is at most \(\pi/\sqrt{3}\). Assuming Chen's spectral height inequality in arbitrary rank, we show that curves with nonintegral \(j\) contribute \(o(d\log d)\), giving the same upper bound for all curves. A signed heat identity controls both the shortest archimedean frequency and the distribution of Tate parameters at finite places. Independently, we prove \(T(d)\le 49d^2\) under the absolute spectral height inequality on the projective line and the stated small-degree classifications. A basis obtained from multiplication on the curve simplifies the interpolation determinant.
\end{abstract}

\section{Introduction}\label{sec:intro}
For a number field \(K\) and an elliptic curve \(E/K\), put \(d=[K:\Q]\). We consider
\[
 T(d)=\max_{\substack{[K:\Q]=d\\E/K}}\# E(K)_{\tor}.
\]
Write \(T_{\rm int}(d)\) and \(T_{\rm pole}(d)\) for the same maxima subject to
\(j(E)\in\cO_K\) and \(j(E)\notin\cO_K\), respectively. Merel's theorem \cite{Merel} gives finiteness. Curves with complex multiplication are included throughout. All logarithms are natural.

Hindry and Silverman \cite[pp.~97--100]{HS} obtained an upper bound of order \(d\log d\) for integral invariants. We ask how much of the diagonal term in a local height sum can be assigned to a single complex place, and whether a curve with a pole of \(j\) can attain that scale.
\begin{theorem}\label[theorem]{thm:asym}
One has unconditionally
\begin{equation}\label{eq:int}
 \limsup_{d\to\infty}\frac{T_{\rm int}(d)}{d\log d}\le\frac{\pi}{\sqrt3}.
\end{equation}
Assume the arbitrary-rank spectral height comparison of Chen \cite[Theorem~2.1, p.~5, and \S3.1]{Chen}, with its stated inputs. Then
\begin{equation}\label{eq:all}
 T_{\rm pole}(d)=o(d\log d),\qquad
 \limsup_{d\to\infty}\frac{T(d)}{d\log d}\le\frac{\pi}{\sqrt3}.
\end{equation}
\end{theorem}
The last assertion follows by taking the larger of the two maxima. We make no assertion of optimality.

\begin{theorem}\label[theorem]{thm:main}
Assume the stable absolute spectral height inequality of OpenAI \cite[Theorem~2.1, p.~9]{ASH} and the small-degree results in \cref{sec:quad}. For every integer \(d\ge1\),
\begin{equation}\label{eq:uniform}
                         T(d)\le49d^2 .
\end{equation}
\end{theorem}
The polynomial bound of Alp\"oge, Anonymous and Claude \cite{AAC} motivated the explicit problem. The proof of \eqref{eq:all} is independent of \eqref{eq:uniform}, and the proof of \eqref{eq:uniform} is independent of the arbitrary-rank extension. We impose no additional Riemann hypothesis.

\subsection{Proof strategy}
In \cref{sec:heat} we combine the omitted origin with the nonzero period vectors. A change of time on each primitive ray makes the error in a signed test bounded. At a complex place the local weight is \(2/d\). This factor and the least possible reduced imaginary part give the coefficient in \eqref{eq:int}.

For a nonintegral invariant the same identity forces a positive amount of height at places where a marked point of order \(b\) maps to a generator of the order-\(b\) subgroup of the Tate circle. We collect its conjugates into a subspace of jets on \(X_1(b)\). A comparison with the jets at rational cusps contradicts the spectral inequality. Only an upper bound for the number of relative conjugates is needed. In \cref{prop:weak} we isolate a weaker sufficient inequality on ordinary matrices and quantify the loss it can tolerate.

For \eqref{eq:uniform} we start with a counterexample of smallest degree. The spectral test in \cref{sec:spec} and the interpolation argument ending in \cref{sec:finish} give incompatible bounds for the same weighted sum of local losses. We use the full inverse images of torsion points under multiplication to control each column of the determinant separately. A local change of basis then gives the gain at a pole.

\section{One identity for all characters}\label{sec:heat}
Let \(G\subset E(K)\) be a finite subgroup of order \(M\ge2\) and exponent \(b\). Put
\[
 R=M/d,\quad h_v=\log^+|j(E)|_v,\quad
 h=h_j=\sum_v\omega_v h_v=\hinf+\hfin,\qquad
 \omega_v=[K_v:\Q_{p(v)}]/d .
\]
Here \(\log^+u=\log\max(1,u)\), absolute values extend the usual ones on \(\Q\), and \(\Q_\infty=\R\). The subscripts on \(h\) separate infinite and finite places. At a finite place over \(p\), write \(e_v,f_v,q_v=p^{f_v}\) for the ramification index, residue degree and residue cardinality, respectively. Write \(\ord_v\) for the discrete valuation with value group \(\Z\). For the invariant N\'eron functions of Baker and Petsche \cite[\S\S2--3]{BP},
\begin{equation}\label{eq:nt}
       \sum_v\omega_v\ell_v(P)=\widehat h(P)=0
                    \qquad(P\in G\setminus\{O\}).
\end{equation}
These local functions are unchanged by finite extension, and the weights add. All sums on \(G\) use counting measure. We identify \(\widehat G\) with \(\Hom(G,\R/\Z)\), using additive notation for the frequency condition. In character sums we use its multiplicative form, so that \(\overline{\chi(P)}\) denotes the exponential of \(-2\pi i\) times the additive value.

\subsection{The two finite terms}
At a pole put \(\nu_v=-\ord_v j>0\), \(\mu_v=\omega_v h_v=\nu_v\log q_v/d\).
Over an extension of \(K_v\) of degree at most two the curve is a Tate curve with parameter \(q\in K_v\), \(-\log|q|_v=h_v\) \cite[Appendix C, \S14]{AEC}. For a representative \(z_P\) in the multiplicative group define
\[
 r_v(P)=\frac{\log|z_P|_v}{\log|q|_v}\pmod{\Z},\qquad a_v=|r_v(G)|.
\]
The map is a homomorphism defined up to sign. In the nonsplit case the nontrivial field automorphism acts with inversion, so \(2r_v(P)=0\). In the split case the value group gives \(a_v\mid\nu_v\). Thus
\begin{equation}\label{eq:split}
 a_v\mid2\nu_v,\qquad a_v>2\ \Longrightarrow\
           E/K_v\text{ is split Tate and }a_v\mid\nu_v .
\end{equation}
The kernel in \(G\) consists of roots of unity in the splitting field, by taking the unique representative of absolute value one.

For \(P\ne O\) write \(\ell_v(P)=I_v(P)+(h_v/2)B_2(r_v(P))\), where
\(B_2(u)=\{u\}^2-\{u\}+1/6\). At a nonpole the second term is zero. The first term vanishes off the formal group of the good or split model. On that group it equals \(-\log|z|_v\) for a formal parameter \(z\). Define
\[
 F_\chi=\sum_{v\nmid\infty}\omega_v\sum_{P\ne O} I_v(P)\overline{\chi(P)},\qquad
 B_\chi=\sum_{\nu_v>0}\frac{\mu_v}2\sum_{P\in G}B_2(r_v(P))\overline{\chi(P)} .
\]
The notation \(P\ne O\) in a sum refers to \(G\), and \(\nu_v>0\) ranges over finite poles. The periodic Fourier series of \(B_2/2\) gives
\begin{equation}\label{eq:four}
 B_\chi=M\sum_{\nu_v>0}\mu_v\!
      \sum_{\substack{n\in\Z\setminus\{0\}\\nr_v=\chi}}\frac1{4\pi^2n^2}\ge0,
 \qquad \sum_\chi B_\chi=M\hfin/12 .
\end{equation}
In particular \(B_1=(M/12)\sum_{\nu_v>0}\mu_v/a_v^2\), where \(1\) denotes the trivial character.

Symmetry under negation makes these sums real. We have \(F_1\ge0\) and, for every character,
\begin{equation}\label{eq:formal}
 -F_\chi\le\sum_{p\mid b}\frac{\log p}{p-1}
          \ll \log\log(9M),\qquad -F_\chi\le\log M .
\end{equation}
Indeed, in residue characteristic \(p\) the formal torsion is \(p\)-primary. Its nonzero parameters have valuation at most \(1/(p-1)\) in units where \(p\) has valuation one. Otherwise the linear term of the formal logarithm strictly dominates, since its coefficient of degree \(i\) lies in \(\cO_v/i\) after extension and \(\ord_p(i)\le(i-1)/(p-1)\). The logarithm kills torsion. For \(t>0\) the set \(I_v\ge t\), with \(O\) added, is a subgroup. Its character sum is nonnegative, so removing \(O\) costs at most one. Integration in \(t\) proves the first inequality. Split the prime sum at \(\log(3M)\) and use Mertens' estimate \cite[Ch.~4]{Apo} below the cutoff and \(\sum_{p\mid b}\log p\le\log M\) above it. The latter inequality also gives the explicit bound.

\subsection{Heat on the inverse image lattice}
At each infinite place take \(\tau\) in the standard fundamental domain, put \(y_v=\Im\tau\), and use the lattice \(\Lambda=(\Z+\tau\Z)/\sqrt{y_v}\) of area one. With the place suppressed, write
\[
 K_s(z)=\frac1{2s}\sum_{\lambda\in\Lambda}\ee^{-\pi|z+\lambda|^2/(2s)},\quad
 \ell_t(z)=\sum_{\xi\in\Lambda^*\setminus\{0\}}
      \frac{\ee^{-2\pi t|\xi|^2}}{2\pi|\xi|^2}\ee^{2\pi i\langle\xi,z\rangle}.
\]
Here \(\Lambda^*\) is the Euclidean dual. Poisson summation and the Green function normalization of \cite[(12)--(16), Lemmas~23 and~25, pp.~28 and~30 of the preprint]{BP} give
\[
 \ell_v(z)=\ell_t(z)+\int_0^t(K_s(z)-1)\,\dee s\quad(z\ne O),
 \qquad \ell_t(0)\le h_v/12+\tfrac12\log(1/t)+11/5
 \quad(0<t\le1).
\]
For this place let \(\Lambda'\) be the inverse image of \(G\) in \(\C\), and set
\[
 A_{v,t}(\chi)=\sum_{z\in\Lambda'\setminus\{0\}}\overline{\chi(z\bmod\Lambda)}
      \int_0^t\ee^{-\pi|z|^2/(2s)}\frac{\dee s}{2s}.
\]
The terms from nonzero vectors of \(\Lambda\) alone give a sum \(A^0_{v,t}\). Since \(\partial_t\ell_t(0)=1-K_t(0)\), the expression
\[
 C_v=\ell_t(0)+A^0_{v,t}-t-\tfrac12\log(1/t)
\]
is constant. Letting \(t\downarrow0\) gives \(C_v\le h_v/12+11/5\). The sum \(A^0_{v,t}\) tends to zero by Gaussian decay.

Let \(\langle\,\cdot\,\rangle_\infty\) denote the weighted archimedean sum. Put
\(A_t(\chi)=\langle A_{v,t}(\chi)\rangle_\infty\) and
\(S_t(\chi)=\langle\sum_{P\in G}\ell_t(P)\overline{\chi(P)}\rangle_\infty\).
By orthogonality,
\begin{equation}\label{eq:freq}
 S_t(\chi)=M\sum_{v\mid\infty}\omega_v
 \sum_{\substack{0\ne\xi\in\Lambda_v^*\\ \xi|_G=\chi}}
 \frac{\ee^{-2\pi t|\xi|^2}}{2\pi|\xi|^2}\ge0 .
\end{equation}

\begin{lemma}\label[lemma]{lem:heat}
For every \(t>0\) one has
\begin{equation}\label{eq:heat}
 S_t(\chi)+A_t(\chi)+B_\chi
 =\langle C_v\rangle_\infty+\tfrac12\log(1/t)+Mt\ind_{\chi=1}
                   +\hfin/12-F_\chi .
\end{equation}
For every positive integer \(k\) one has \(|A_{t/k^2}(\chi)|\le A_t(1)/k\).
\end{lemma}
\begin{proof}
Sum \eqref{eq:nt} against \(\overline\chi\). At infinity the off-origin integrals give \(A_{v,t}(\chi)-A^0_{v,t}-t(M\ind_{\chi=1}-1)\), and the Fourier sum omits \(\ell_t(0)\). At the poles the omitted term is \(\hfin/12\) after averaging. This gives the identity. For the bound, discard the characters and substitute \(s=u/k^2\). Along each primitive ray of \(\Lambda'\) use
\(\sum_{n\ge1}\ee^{-c k^2 n^2}\le k^{-1}\sum_{n\ge1}\ee^{-c n^2}\)
for \(c>0\), by grouping the latter sum in blocks of \(k\) terms. All series here are absolutely convergent.
\end{proof}

Set \(T=1/M\) in this section, and put
\[
 \cA=h+6\log M+39,\qquad A_1=(1+1/M)\cA+24\log M .
\]
At \(t=T,\chi=1\), the three terms on the left of \eqref{eq:heat} are nonnegative and their sum is at most \(\cA/12\). In particular
\begin{equation}\label{eq:moment}
             \sum_{\nu_v>0}\frac{\mu_v}{a_v^2}\le\frac{\cA}{M}.
\end{equation}
Taking \(k=M\) and \(t=M^{-3}\) for the new time, \eqref{eq:formal} gives
\(S_t(\chi)+B_\chi\le A_1/12\).
By keeping the term \(n=1\) in \eqref{eq:four}, or the frequency dual to the second period in \eqref{eq:freq}, of squared length \(1/y_v\), we obtain
\begin{equation}\label{eq:char}
 \mu_v\le\frac{\pi^2 A_1}{3M},\qquad
 y_v\le\frac{\pi A_1}{6\omega_v M}\exp\!\left(\frac{2\pi}{M^3 y_v}\right).
\end{equation}
Each test may use a different character. The first inequality holds also for the sum of the masses at all poles giving a fixed phase up to sign, by using \(n=1\) or \(n=-1\) at each such pole.

\subsection{Integral invariants}
\begin{proof}[Proof of \eqref{eq:int}]
Take a sequence with \(d\to\infty\) and \(R\ge c\log d\) for some fixed \(c>0\). Since \(h=\hinf\) and \(h_v\le 2\pi y_v+2.31\le10y_v\) by \cite[Proposition~2.1]{BLP}, \eqref{eq:char} gives
\[
 R\max_{v\mid\infty} y_v\ll \log M+\max_{v\mid\infty}y_v .
\]
Absorb the last term. As \(\log M=\log d+\log R\), we have \(y_v=O_c(1)\), \(R\ll_c\log M\) and \(\log M\sim\log d\). In particular \(h=O_c(1)\).

There is a complex place for all sufficiently large \(d\). Indeed, at a real place conjugation acts by an orthogonal reflection \(J\) preserving \(\Lambda_v\) and fixing \(G\) pointwise. A dual basis of bounded length exists since the parameters lie in a compact set. For some basis vector \(\xi\) the vector \(\xi-J^*\xi\) is nonzero. It is bounded and trivial on \(G\), so this place contributes \(\gg_c M/d\) to \(S_T(1)\). Since \(S_T(1)\le\cA/12\), the number of real places is \(O_c(1)\).

Now put \(k=\lceil\log(2M)\rceil\), \(t=T/k^2\). Then \(|A_t(\chi)|\le\cA/(12k)=O_c(1)\). By \eqref{eq:formal} and \eqref{eq:heat},
\[
 S_t(\chi)\le\tfrac12\log M+O_c(\log\log(9M)).
\]
At one complex place \(v\) use the second dual frequency again. Its weight is \(2/d\), so
\[
 \frac{M y_v}{\pi d}\ee^{-2\pi t/y_v}
 \le\tfrac12\log M+O_c(\log\log(9M)).
\]
Since \(y_v\ge\sqrt3/2\), the desired upper limit follows. Sequences on which the normalized order tends to zero require no estimate.
\end{proof}

\section{Poles with a primitive phase}\label{sec:poles}
We now prove the first assertion of \eqref{eq:all}. Suppose it fails. Along a sequence with \(d\to\infty\) write
\[
 G=\langle P\rangle\oplus\langle Q\rangle,\quad |P|=b,\quad |Q|=a\mid b,
 \qquad M=ab,\qquad R=M/d\gg\log d .
\]
In particular \(b\to\infty\), \(R\gg\log M\) since \(\log M=\log d+\log R\), and \(j\) has a finite pole. Implied constants may depend on the fixed lower bound for \(R/\log d\).

\begin{lemma}\label[lemma]{lem:poles}
Put \(\beta=\varphi(b)/b\). A pole is called primitive if \(r_v(P)\) has exact order \(b\). Then
\begin{equation}\label{eq:high}
 h\gg Rb,\qquad
 \sum_{\substack{v\ {\rm primitive}\\p(v)\nmid6a}}\mu_v\gg\beta h,\qquad
 \sum_{v:\,r_v(P)=\pm x}\mu_v\ll h/b \quad (x\in\R/\Z).
\end{equation}
The last sum is over poles only.
\end{lemma}
\begin{proof}
First, \(h/\log M\to\infty\). Otherwise on a subsequence \(h=O(\log M)\), so at any pole \eqref{eq:char} gives \(\nu_v\log q_v\ll(\log M)/R\ll1\). Both \(\nu_v\) and \(q_v\) are bounded. Over the splitting field the prime-to-\(p\) roots of unity inject into a residue field of size at most \(q_v^2\). A root of order \(p^n>1\) requires \(\varphi(p^n)\le2e_v\) by cyclotomic ramification. Thus the \(p\)-part has order at most \(4d\). By \eqref{eq:split},
\(M\le 2\nu_v(q_v^2-1)4d\), a contradiction.

It follows from \eqref{eq:char} that \(\hinf\ll h/R\), using \(h_v\le10y_v\) at infinity, and that each phase up to sign has mass \(O(h/M)\). There are at most \(a\) characters above a specified value on \(P\), giving the last estimate in \eqref{eq:high}. Since \(\hfin\sim h\), the moment bound \eqref{eq:moment} yields some \(a_v\gg\sqrt M\). At this pole
\(h\gg M\mu_v\gg R\sqrt M\).

We can now use \eqref{eq:heat} at \(t=M^{-3}\) with an error small compared with \(\beta h\). Uniformly in \(\chi\),
\[
 B_\chi\le \hfin/12+O(\log M+h/R).
\]
Indeed the infinite constant is at most \(\hinf/12+11/5\), and \(|A_t(\chi)|\le\cA/(12M)\). Let \(\mathcal U\) consist of the \(M\beta\) characters whose restriction to \(\langle P\rangle\) has order \(b\). Summing the upper bound over the complement and using \eqref{eq:four} gives
\[
 \sum_{\chi\in\mathcal U} B_\chi
 \ge M\beta\hfin/12-O\big(M(\log M+h/R)\big)\gg M\beta h ,
\]
since \(\beta^{-1}\ll\log\log(9b)\) by Mertens' estimate \cite[Ch.~4]{Apo}, splitting the prime divisors at \(\log(3b)\). Only primitive poles contribute to this sum, and a pole contributes at most \(M\mu_v/12\).

The Weil pairing gives \(\Q(\mu_a)\subset K\). Over \(p\mid a\), absolute ramification indices are at least \(\varphi(p^{\ord_p a})\). Each pole has mass \(O(h/M)\), so discarding the primes dividing \(6a\) costs at most
\[
 \ll \frac{h}{R}\left(2+\sum_{p\mid a}\frac1{p-1}\right)
 \ll \frac{h}{R}(1+\log(1/\beta))=o(\beta h).
\]
At any remaining primitive pole \(a_v=b>2\), so \(b\mid\nu_v\) by \eqref{eq:split}. Now \(h\gg M\mu_v\gg Rb\), as required.
\end{proof}

\subsection{Relative conjugates}
Put \(B=\Q(\mu_a,i)\), where \(i^2=-1\), and let \(y=(E,P)\) denote the point of \(X_1(b)\). Set \(J=B(y)\), \(r=[J:B]\). Since \(B\subset K(i)\) and \(y\) is defined over \(K\),
\begin{equation}\label{eq:r}
       r\le d/\varphi(a)=\frac{b}{R}\frac a{\varphi(a)}
                   \ll\frac{b\log\log(9b)}R .
\end{equation}
Indeed \(B/\Q(\mu_a)\) has degree one or two, and \([KB:K]\le[B:\Q(\mu_a)]\). For large \(b\) the marked curve is defined over \(J\), for instance by the intrinsic normalization in \eqref{eq:model} below. Its base change to \(KB\) is the given pair. The mass of a pole, summed over all extensions, is invariant under base change. The phase of \(P\) up to sign is also invariant. Comparing both fields in \(KB\) transfers the two mass estimates of \eqref{eq:high} to \(J\). In particular we need no assumption that the whole group is rational over \(J\).

Write \(v\mid p\) for a place of \(B\), \(n_v=[B_v:\Q_p]/[B:\Q]\), and \(w\mid v\) for a place of \(J\) of relative ramification index \(e_w\) and residue degree \(f_w\). Restrict to \(p\nmid6a\), so \(B_v\) is unramified. At a primitive pole with \(m_w=-\ord_w j\) put
\begin{equation}\label{eq:mass}
 \lambda_w=\frac{m_w\log p}{be_w}\ge\frac{\log p}{e_w},\qquad
 \mu_w=\frac{n_v}r e_w f_w b\lambda_w .
\end{equation}
Here \(b\mid m_w\) by applying \eqref{eq:split} to \(P\) over \(J\). The signed phase \(x\) is the class of the numerator of \(r_w(P)\) modulo \(b\), up to sign. Choose a dyadic integer \(U\) and select the primitive poles away from \(6a\) with \(U\le e_w<2U\), so that their total mass satisfies
\begin{equation}\label{eq:select}
          H_* = f h,\qquad 1\ge f\gg\beta/\sqrt U,\qquad 1\le U\le r .
\end{equation}
Such a choice follows by summing \eqref{eq:high} over the dyadic intervals and using \(\sum_{j\ge0}2^{-j/2}<\infty\). Above any \(v\) there are at most \(r/U\) selected places.

\section{The comparison for filtered subspaces}\label{sec:chen}
Here \(B=\Q(\mu_a,i)\) is totally imaginary and Galois. We record the specialization of \cite[Theorem~2.1, p.~5]{Chen} that will be used. We take the comparison with its full local volume rule as an input, including the product formula, jet rules and calibration specified in \cite[\S1.3, p.~3]{Chen}. We verify the normalization and the local lower bound because the dimension of the ambient space will grow. In this section \(q\) denotes a rational prime and \(\nu_q=-\log|\cdot|_q\), so \(\nu_q(q)=\log q\).

\subsection{The data and the mass condition}
Let \(W\subset B^n\) have dimension \(l<n\). For a subspace \(D\) write \(\mathcal H(D)\) for its absolute Pl\"ucker height, Euclidean on exterior powers at infinity and maximum norm at finite places. In particular the ambient height is zero. Let \(\mathcal G=\Gal(B/\Q)\) and take \(I=[1,3/2)\), \(J_0=\int_I du/u^2=1/3\). At label \(g\in\mathcal G\), use the same subspace \(g^{-1}W\) for each of \(L\) layers on \(I\) and no layers elsewhere. After applying \(g\) the measured space is \(W\).

At finitely many \(v\) over \(q\nmid6a\) use a flag defined over \(\Q\) with nonincreasing weights \(b_{v,i}\ge0\). Put
\[
 H_v(s)=\text{span of the flag rows of weight at least }s,\quad
 B_v^*=\sum_i b_{v,i},\quad S_v=\int_0^\infty\mathcal H(H_v(s))\,ds .
\]
Choose a rational adapted basis in \(\mathrm{GL}_n(\Z_q)\), possible by successive saturation. Center the weights by subtracting \(B_v^*/n\). All other weights are zero. For \(Z\subset B^n\) write \(z=\dim Z\).
We require the following inequality for every \(Z\).
\begin{equation}
\begin{split}
 &J_0 L\left(\frac1{|\mathcal G|}\sum_g\dim(Z\cap g^{-1}W)
                                    -\frac{lz}{n}\right)\\
 &+\sum_v n_v\left(\int_0^\infty\dim(Z\cap H_v(s))\,ds
                                    -\frac{B_v^* z}{n}\right)\le0 .
\end{split}\label{eq:H7}
\end{equation}
This is precisely (2.1)--(2.2) in \cite{Chen}. Different places above one rational prime can use different rational flags. The condition will be enforced by extra flags, with their costs included.

\subsection{Normalization of the comparison}
Let \(D_v^+\) be the integrated pivot sum for \(W\) in an integral saturated basis, with the uncentered shifts \(u b_{v,i}\), at the places with flags. Use one evaluated label and the measure \(du/u^2\) on \(I\). The local calculation is given below. Under \eqref{eq:H7}, \cite[Theorem~2.1]{Chen} gives
\begin{equation}
 \begin{split}
 \sum_{v\ {\rm flagged}}n_vD_v^+ \le{}&
 J_0 L\mathcal H(W)+\sum_v n_v S_v\\
 &+O\left(L^2l\log(2a)+\frac{Ll}{n}\sum_v n_v B_v^*\right).
 \end{split}\label{eq:H8}
\end{equation}
All constants outside the named inputs are independent of the rank. We detail the reduction from (2.3)--(2.6) of that paper.

\smallskip\noindent\emph{Height and archimedean terms.}
The \(L\) equal subspaces before evaluation have the same height at every label after absolute averaging. The flag sum telescopes to \(S_v\) since the height of the full space is zero. For the archimedean form take singleton classes, with envelope \(L\) on \(I\) at every label and zero elsewhere. The squared norm of each centered vector is \(L^2(l-l^2/n)\). The reciprocal interval is fixed and lies in \([2/3,1]\). The reflected kernel \(1/(x+y)\) is bounded there, and for each embedding each label has only one reflected partner. Thus the cost divided by \(|\mathcal G|\) is \(O(L^2l)\).

\smallskip\noindent\emph{Unramified places.}
Over \(q\nmid6a\), the Witt tensor ring splits into the factors for the embeddings of the unramified coefficient algebra. Each tests \(W\) with the same rational flag. The entries of the original rational flag basis are fixed by every label, while the evaluated subspace is \(W\) in every factor. Thus averaging over the factors retains exactly one copy of the saturated volume. See also \cite[Proposition~3.2, p.~9]{Chen} for the base-change normalization. There is no different term or scalar contact. No two frequencies in \(I\) have ratio a nontrivial power of \(q\). Centering subtracts \(Ll\log(3/2)B_v^*/n\). Unflagged unramified places have nonnegative saturated pivots.
\smallskip\noindent\emph{Places over \(6a\).}
At \(q\mid6a\) impose no flag. The saturated volume before the contact and different subtractions is nonnegative. Indeed use the original coefficient ring with representatives integral at the tested components and a unit maximal minor there. Each request on the kernel of earlier requests can be divided by the preceding powers of its own parameter integrally. This is the saturated calculation of \cite[\S3.1, pp.~5--7]{Chen}.

Put \(\delta_v=\nu_q(\mathfrak D_{B_v/\Q_q})\), using a generator of the different. For a fixed label the sum of the contacts with the other labels at this frequency is \(\delta_v\). Different residue embeddings are on disjoint factors. On a fixed factor over the unramified part, take a uniformizer \(\pi\) with Eisenstein polynomial \(F\). Evaluation at one of its conjugates gives the usual sum
\[
            \sum_{\pi'\ne\pi}\nu_q(\pi-\pi')=\nu_q(F'(\pi)).
\]
Indeed the evaluation kernel is generated by \(X-[\pi^\flat]\) in the presentation with \(F(X)=0\). Quotienting gives the Witt ring modulo \(F([\pi^\flat])\), a primitive degree-one element generating the Fontaine kernel. This identifies the contact with the displayed distance. In the unramified degree-one case the sum is empty.

Here the mean order is \(Ll/n\). The scalar contact subtraction, including the factor \(n\), is at most \(J_0 L^2l^2\delta_v/(2n)\) per label. The other subtraction is \(J_0 L^2(l-l^2/n)\delta_v/2\). Since \(B\subset\Q(\mu_{4a})\), \(\sum_v n_v\delta_v\le\log(4a)\). This proves \eqref{eq:H8}.

\subsection{The local volume at an unramified flag}
On one factor write \(A=W_{\rm Witt}(\mathcal O_{\C_q^\flat})\), with evaluation \(\theta:A\to\mathcal O_{\C_q}\). Choose compatible roots of \(q\), write \(T_x\) for a multiplicative bracket of valuation \(x\in(\log q)\Q\), and use \(\xi=q-T_{\log q}\) as generator of the kernel. Unramified integral coefficients lift by Witt vectors.

For precision, a saturated basis means a basis of \(W\cap\cO_{B_v}^n\). In the integral flag coordinates lift this basis through the unramified embedding and multiply column \(i\) by \(T_{u b_{v,i}}\). A row acting on an arbitrary column in \(A^n\) gives an output \(z\). Its layer \(j\), starting at zero, reads \(\theta(z/\xi^j)\) on the kernel of all previous requests, with the earlier layers of this row taken first. Use layers \(0,\ldots,L-1\). The sum of the infimal valuations of the successive readings, integrated against \(\dee u/u^2\) over \(I\), is \(D_v^+\). This is the one-factor form of \cite[\S3.1, pp.~5--7]{Chen}. Real shifts are interpreted by continuity from shifts in \((\log q)\Q\).

\begin{lemma}\label[lemma]{lem:localpivot}
Work in the flag basis. Take an integral \(l\times n\) matrix \(C_v\) over a finite extension of \(B_v\) whose rows span \(W\) after extension. Let \(c_v\) be the minimum valuation of its \(l\)-row minors. Select \(s_v^*\) rows. Suppose that for each selected row \(j\) and every column \(i\),
\[
                   \nu_q((C_v)_{ji})+b_{v,i}\ge g_j\ge0.
\]
Then, with the normalization of \eqref{eq:H8},
\begin{equation}
 D_v^+\ \ge\ J_0 L\left(\sum_{j\ {\rm selected}}g_j-c_v
                                     -s_v^* L\log q\right).\label{eq:H9}
\end{equation}
In all cases \(D_v^+\ge0\). The possibly ramified matrix \(C_v\) is used only for ordinary minors.\end{lemma}

\begin{proof}
Fix \(u\in I\). Take a basis \(Y\) of \(W\cap\mathcal O_{B_v}^n\) orthogonal for the row valuation \(\min_i(\nu_q(y_i)+u b_{v,i})\), with values \(\gamma_j\). To construct it, in any saturated basis choose an entry of least shifted valuation, clear its column in other rows by integral operations and continue on the lower rows. The weighted leading rows are independent after scaling the columns by the shifts and dividing each row by its leading size. Indeed their pivot submatrix reduces to an upper triangular matrix with nonzero diagonal. This gives the minimum formula for all exterior powers too. Rational shifts suffice by continuity.

Write \(C_v=A_vY\). The change matrix is integral since \(Y\) has a unit minor, and \(\nu_q(\det A_v)=c_v\). Some \(s_v^*\)-minor of the selected rows of \(A_v\) has valuation at most \(c_v\) by Laplace expansion. The weighted exterior product of the corresponding rows of \(C_v\) has valuation at least \(\sum g_j\) since \(u\ge1\). Expanding in the orthogonal exterior basis shows that the largest \(s_v^*\) of the \(\gamma_j\) sum to at least \(\sum g_j-c_v\).

The same saturated basis may be used at every layer, since all orders on \(W\) equal \(L\). Integral invertible row operations among these rows do not change the sum of the pivots. One can first impose the same layer on every row, then pass to the next layer on their joint kernel. At a fixed layer the determinant valuation of the joint image is unchanged by such operations. This also follows from the saturation rule in \cite[\S3.1, pp.~5--7]{Chen}. The change matrix here is over the unramified coefficient ring.

For one of the chosen orthogonal rows, let \(\gamma\) denote its weighted valuation. A nonzero entry \(q^j b'\) with \(b'\) an unramified unit is lifted as \((T_{\log q}+\xi)^j b'\) with the canonical unramified lift understood. After introducing its column shift \(T_{u b_{v,i}}\), all terms through order \(k\) in \(\xi\) have a common bracket factor \(T_{\gamma-k\log q}\) when \(\gamma\ge k\log q\). Thus for an integral input column, modulo \(\xi^{k+1}\), the output has this same factor.

On the kernel of the earlier \(k\) requests for this row the output is divisible by \(\xi^k\). The bracket has nonzero evaluation under \(\theta\). Therefore \(\xi^k\) divides the remaining factor too, by successive reduction modulo \(\xi\). The \(k\)-th layer, after division and evaluation, has valuation at least \(\gamma-k\log q\). If this number is negative, use zero. Restrictions from other requests can only improve the bound.

Sum over \(0\le k<L\) on the \(s_v^*\) largest rows and use zero on the others. Integration over \(I\) proves \eqref{eq:H9}. In particular a ramification loss from the field containing the individual conjugate points is absent. The collective subspace is defined over the unramified local base. The individual rows may require a ramified extension.\end{proof}

\section{The modular curve and its jets}\label{sec:jetsmod}
The comparison uses two kinds of derivatives. At a conjugate of the marked point we take \(m\) ordinary jets. At a rational cusp we keep \(t\) coefficients in a Tate parameter. The number \(L\) of spectral layers is smaller than \(t\), so the local loss in \cref{lem:localpivot} is negligible even at a ramified marked point.

Put \(D=(\log b)^{1/4}\). Thus \(R\gg D^4\), \(r/b\ll(\log D)/R\) and \(1/f\ll \sqrt U\log D\). Take
\begin{equation}\label{eq:params}
 m=b,\quad k=\left\lceil\frac{b}{D^2(1+\log U)}\right\rceil,\quad
 t=\left\lceil\frac{D b^2}{f}\right\rceil,\quad
 L=\left\lfloor\frac{b^2}{Uf}\right\rfloor .
\end{equation}
In particular \(t<b^3\) eventually, \(L\to\infty\) and \(L\asymp t/(UD)\). We use \(m=b\) to allow even \(r=1\). This choice avoids any lower bound on the degree of the marked point.

\subsection{Surjectivity of evaluation}
On \(X=X_1(b)\) let \(Z_\infty\) be the pole divisor of \(j\). Use the sections of \(\mathcal O_X((k+2)Z_\infty)\), represented by modular forms of weight \(24+12k\) in the Tate trivialization. Write \(n\) for their dimension. Counting nonzero primitive labels modulo sign and using the branch indices over \(0,1728,\infty\) gives
\[
 D_X=\deg Z_\infty=\tfrac12 b^2\prod_{p\mid b}(1-p^{-2}),\qquad
       2g_X-2\le D_X/6,\qquad n\asymp(k+1)b^2 .
\]
For large \(b\) these are fine marked curves in the interior. Restriction to any effective divisor of length \(\le c_0 n\) is surjective for some absolute \(c_0>0\), by Serre duality and the displayed degree bounds.

Indeed the degree of \(j\) is the number of primitive vectors modulo sign, and the two elliptic branch orders are two and three. Bounding the cusp contribution in Riemann--Hurwitz by \(D_X\) gives the genus estimate. The dimension follows from Riemann--Roch. For a divisor of jets, surjectivity follows once the residual degree exceeds \(2g_X-2\).

Here \(mr=o(n)\) and, uniformly for \(1\le U\le r\),
\begin{equation}\label{eq:room}
 \frac{tr}{Un}\ll D^3\frac{(1+\log U)r}{bUf}
 \ll \frac{D^3(\log D)^2}{R}\frac{1+\log U}{\sqrt U}=o(1).
\end{equation}
In particular \(t=o(n)\) since \(U\le r\).

\subsection{Coordinates with controlled coefficients}
Use the short model with invariant differential \(dx/y\) and equation \(y^2=4x^3-g_2x-g_3\). For three nonzero full-level labels summing to zero use the slope in the coordinates \(x,y/2\), with tangency if repeated. Its square is the sum of the three abscissas. These slopes have weight one. By Khuri-Makdisi \cite[Definition~3.2 and Theorems~3.5 and~5.1]{KM}, products of 24 such factors span the forms of weight 24 on a fixed component of the full-level curve.

To obtain rational forms on \(X_1(b)\), sum each product over all completions \((P,A)\) of the distinguished point to a basis, allowing a multiplier \(e_b(P,A)^j\), \(0\le j<b\), in the summand. Equivariance makes each sum rational. Fourier inversion in \(j\) selects a prescribed pairing after scalar extension. This gives the trace from the corresponding full-level component. Pullback followed by trace multiplies by the covering degree. Hence these sums span the entire space of weight 24. Denote them by \(F_i\).

Choose a rational basis among
\begin{equation}
                   F_i\, E_4^{3u}\Delta^{k-u},\qquad 0\le u\le k .\label{eq:H12}
\end{equation}
Here \(E_4\) is the normalized Eisenstein series and \(\Delta\) the normalized discriminant. They give the \(j\)-pencil \(E_4^3,\Delta\) without base points. The pencil exact sequence gives surjectivity at each multiplication step since \(H^1(X,\mathcal O_X(l Z_\infty))=0\) for \(l\ge1\).

\smallskip\noindent\emph{Rational cusps.}
At a primitive phase \(x\) the parameter \(T\) can be chosen with Tate parameter \(T^b\) and \(P=T^x\) in the multiplicative uniformization. A unit exponent \(x\) absorbs the root of unity into \(T\). The cusp is rational and has width \(b\), by the integral translations of the period. Distinct unit classes up to sign give distinct cusps. In the Tate trivialization the first \(t\) coefficient rows in \eqref{eq:H12} span a rational subspace \(U_x\subset\Q^n\) of dimension \(t\).

\subsection{The height of a cusp flag}
We require an estimate for the first \(t\) rows in a single basis for every cusp. The coefficients of \(F_i\) through order \(b^3\) have a common denominator dividing \((12b)^{C}\) and archimedean absolute values at most \(b^C\) for an absolute \(C\).

To see this, on a reduced complex lattice use \(z=s_0+\alpha\tau\) for a nonzero label, \(0\le\alpha<1\), and
\[
 S=(2\pi i)^{-1}\partial_z\log\vartheta_1(z,\tau)+\alpha,\quad
 X_0=(2\pi i)^{-2}\wp(z),\quad Y_0=(2\pi i)^{-3}\wp'(z).
\]
We use \(\vartheta_1(z,\tau)=\theta_1(\pi z\mid\tau)\) in the convention of \cite{DLMF}. The zeta addition law \cite[(23.6.13), (23.10.2)]{DLMF} expresses the slope at \(A,B\) as \(S_{A+B}-S_A-S_B\). The product for the odd theta function \cite[(20.5.1)]{DLMF} gives a constant of denominator dividing \(2b\) and geometric series in \(\zeta T^j\) with \(j\ge1\) and \(\zeta\in\mu_b\). For horizontal labels one also has a term with denominator \(1-\zeta\), \(\zeta\ne1\). Its inverse is integral after multiplication by \(b\) and is \(O(b)\) in every complex embedding. Below the cutoff there are polynomially many terms. Taking fixed products and summing over at most \(b^2\) completions proves the estimate, since the resulting coefficients are rational.

\smallskip\noindent\emph{The varying part of the weight.}
Both \(E_4^3\) and \(\Delta\) have integer coefficients in \(T^b\) with polynomial growth. For the latter use \((E_4^3-E_6^2)/1728\). A coefficientwise absolute majorant for each is \(C(1-T^b)^{-C}\). The logarithm of the sum of absolute coefficients through \(t\) in a product of \(k\) factors is therefore \(O(k\log(2+t/(bk)))\) by the binomial bound.
Each coefficient row therefore has Euclidean logarithmic height at most
\begin{equation}
 \mathcal C=C\big(\log b+k\log(2+t/(bk))\big)
       \ll b\,\frac{\log D}{D^2}=o(m/D).\label{eq:H13}
\end{equation}
Indeed \(\log(2+t/(bk))\ll \log D+\log U\), using \eqref{eq:select} and \eqref{eq:params}. The ceiling in \(k\) adds \(O(\log b)\). A direct sum of \(s\) such cusp spaces has height at most \(st\mathcal C\) by the exterior product inequality. The sum is direct whenever \(st\le c_0n\).

\subsection{Jets at the relative conjugates}
Take \(W\subset B^n\) spanned by the evaluation rows and their first \(m-1\) derivatives at all \(r\) conjugates of \(y\) over \(B\). The collection descends as a subspace since the divisor of jets is Galois invariant. Its dimension is \(l=mr\). For explicit rows use the iterated Serre derivative
\[
       \mathcal D_w=(2\pi i)^{-1}\partial_\tau-w E_2/12
\]
at the current weight \(w\), taking the label along its torsion section. It raises the weight by two. Its leading differential in a local uniformizing coordinate is nonzero in the smooth interior, so this gives the same spaces of jets.

\smallskip\noindent\emph{Bounds under differentiation.}
In the above normalization \(g_2=E_4/12,\ g_3=-E_6/216\). Suppress the subscript on \(X_0,Y_0\) in this display. Then
\begin{equation}
 \begin{array}{ll}
 \mathcal D S=-S X-Y/2,&\mathcal D X=2X^2+SY-g_2/3,\\
 \mathcal D Y=3XY+S(6X^2-g_2/2),&
 \mathcal D g_2=6g_3,\quad\mathcal D g_3=g_2^2/3 .
 \end{array}\label{eq:H14}
\end{equation}
With \(\partial=(2\pi i)^{-1}\partial_z\), use \(\partial S=-X+E_2/12\), \(\partial X=Y\), \(\partial Y=6X^2-g_2/2\). Keeping \(s_0,\alpha\) fixed, let \(\delta=(2\pi i)^{-1}(\partial_\tau+\alpha\partial_z)\). Then \([\delta,\partial]=0\), and the heat equation \cite[(20.13.1)]{DLMF} yields
\(\delta S=\partial^2 S/2+S\partial S\).
Subtracting \(E_2 S/12\) gives the first identity. Differentiating with \(\partial\), replacing \(\partial S,\partial X,\partial Y\) as above, and using \cite[\S5.1, (53) and Proposition~15, pp.~48--49]{Zagier} gives the other identities in \eqref{eq:H14}. The pairing multiplier is constant.
\subsection{Heights of the evaluation rows}
At each point one may choose the invariant differential freely, since a row of order \(j\) is homogeneous of weight \(24+12k+2j\). Normalize the discriminant to one over an algebraic extension. In this model the local log maximum of 1 and the quantities in \eqref{eq:H14} for all nonzero labels is bounded by
\[
                   C(\log^+|j(E)|_v+\epsilon_v),
          \qquad \sum_v\rho_v\epsilon_v\ll\log b .
\]
Here \(\rho_v\) denotes the normalized local degree in a field containing the chosen model and the labels. The derivative index \(j\) is distinct from \(j(E)\).

\smallskip\noindent\emph{Finite places.}
On a good long integral equation a nonzero formal torsion parameter of order dividing \(b\) has valuation at most \(\nu_q(b)\) by the constant term of \([b](T)/T\). The abscissa costs at most twice this valuation. Passage to short form uses bounded powers of 2 and 3. The equation bounds the ordinate, and the square of the slope bounds slopes including tangents. If a label \(A\) has order \(s\), the addition law gives
\[
             s S_A=-\sum_{i=1}^{s-2}\operatorname{slope}(iA,A).
\]
Indeed \(S_{-A}=-S_A\) and the differences telescope. The same bounds hold on the integral Tate model since only points in the formal neighborhood of the origin can have nonintegral abscissa. Rescaling to discriminant one at a pole costs \(O(\log^+|j(E)|_v)\).

\smallskip\noindent\emph{Infinite places and differentiation.}
On a reduced lattice the distance to the period lattice of a nonzero label is at least \(1/b\). The usual expansions of \(\wp,\wp'\) and the theta product give polynomial bounds in \(b\), before discriminant normalization. The rescaling costs \(O(1+\log^+|j(E)|_v)\). Formula \eqref{eq:H14} differentiates by a fixed weighted derivation. At each step the sum of absolute coefficients grows by at most \(C(k+m+1)\), and only a fixed denominator is added. The initial products in \eqref{eq:H12} cost \(O(k+\log b)\) in coefficient height. For \(k,m\ll b\) the sum of the local row bounds per point is \(O(m(k+m+1)(h+\log b))\) after averaging over conjugates.

\subsection{Local approximation and the common minor}
At a base place \(v\) with selected poles, realize all the conjugates over \(B_v\) in an algebraic closure. Here and below \(q\) is the rational prime under \(v\), as in \cref{sec:chen}. Over \(w\mid v\) there are \(e_w f_w\) of them. For rows at a selected pole choose the Tate differential. Multiply the row of derivative order \(j\) by \((12b)^{C+j}\), with a sufficiently large fixed \(C\). At a primitive cusp these rows are integral power series in \(T\). Indeed \eqref{eq:H13} used a denominator bound that works at every coefficient regardless of the cutoff. Each derivative uses \(T\,d/dT\) divided by \(b\) and a multiple of \(E_2/12\).

The first \(t\) coefficients of a derivative row lie in the span of the first \(t\) original coefficient rows. Consequently, in coordinates for any integral unimodular flag beginning with a subspace containing \(U_x\), all coordinates outside that subspace have valuation at least \(t\lambda_w\). This conclusion uses the integral tail of the series. It does not require that any particular coefficient minor be a unit. At other rows over \(v\) divide by a coordinate of largest absolute value. Denote the minimum valuation of the full row minors of the resulting integral matrix by \(c_v\).

\begin{lemma}\label[lemma]{lem:content} Summing over base places with selected poles,
\begin{equation}
           \mathcal H(W)+\sum_v n_v c_v
                         \ll m^2 r(h+\log b).\label{eq:H15}
\end{equation}
\end{lemma}
\begin{proof}
Compute the Pl\"ucker height first with the global discriminant-one rows over a common normal field. At a selected pole the inverse of the local change of differential costs \((24+12k+2j)\log^+|j(E)|_w/12\) per row. Undoing the integer multipliers costs \(O(m^2 r\log b)\) in the sum. At all other rows use the row estimates above, with Hadamard at infinity. More explicitly, if \(R_{v,j}=a_{v,j}C_{v,j}\) expresses each original row in terms of the integral rows used at that place, then
\[
 \log\|\textstyle\bigwedge_j R_{v,j}\|_v
             =\sum_j\log|a_{v,j}|_v-c_v.
\]
The change to the integral flag basis preserves the norm of the exterior product. This explains why no further determinant estimate is needed at the selected places. Averaging over the normal field counts the \(r\) relative conjugates with their correct weights. As \(k=O(m)\), this proves \eqref{eq:H15}.\end{proof}
\section{Comparison with the cusp flags}\label{sec:endpole}
\subsection{Local gains}
At \(v\) with selected poles put
\[
 \alpha_{vx}=t\max_{w\mid v,\ {\rm selected\ at}\ x}\lambda_w,
 \qquad H_v(s)=\sum_{x:\,\alpha_{vx}\ge s}U_x\qquad(s>0),
\]
using zero for an empty maximum. These are rational partial flags, completed arbitrarily inside equal-weight blocks. Each sum is direct by \eqref{eq:room}. Define
\[
 A_*=\sum_v n_v\sum_x\alpha_{vx},\qquad
 B_*=t A_*,\qquad b_*=\max_x\sum_v n_v\alpha_{vx}.
\]
The quantity \(B_*\) is the total uncentered weight of these flags. By \eqref{eq:high}, \eqref{eq:mass}, \eqref{eq:select} and \eqref{eq:H13},
\begin{equation}
 A_*\le\frac{trH_*}{Ub},\qquad b_*\ll\frac{trh}{Ub^2},
                 \qquad\sum_v n_v S_v\le\mathcal C B_* .\label{eq:H16}
\end{equation}
Taking the maximum over poles in one phase only decreases the sum of the positive contributions.

\smallskip\noindent\emph{Summing the local readings.}
Use the integral matrix from \eqref{eq:H15}. At every selected \(w\), each of the \(m e_w f_w\) rows satisfies the premise of \eqref{eq:H9} with \(g_j=t\lambda_w\). Indeed the flag contains \(U_x\) through weight \(\alpha_{vx}\), and every coordinate outside that subspace has at least the required valuation. By \eqref{eq:mass} and \eqref{eq:params}, for sufficiently large \(b\),
\[
                  L\log q\le\frac{t\log q}{8U}
                                \le\frac14 t\lambda_w .
\]
After summing \eqref{eq:H9} we obtain
\begin{equation}
 \sum_v n_v D_v^+
  \ \ge\ J_0 L\left(\frac{3mtrH_*}{4b}-\sum_v n_v c_v\right).\label{eq:H17}
\end{equation}
Here the sums can be confined to the selected base places. Extra places with nonnegative uncentered readings can be included on the left. No assumption of distinct phases at different poles entered the count of rows.

\subsection{Bounding the defect of semistability}
We prove that for any subspace \(Z\) of dimension \(z\),
\begin{equation}
       \sum_v n_v\int_0^\infty\dim(Z\cap H_v(s))\,ds
                          \ll (b_*+B_*/n)z .\label{eq:H18}
\end{equation}
The naive estimate obtained by testing the cusps one by one need not work for sums of subspaces.

Record each nonempty set \(S=\{x:\alpha_{vx}\ge s\}\) with weight \(w_S\) equal to the combined interval lengths times \(n_v\). Then \(\sum w_S|S|=A_*\), and \(\sum_{S\ni x}w_S\le b_*\). All have size at most \(r/U=o(N_0)\) with \(N_0=\lfloor c_0n/t\rfloor\). For arbitrary sets \(D\) of cusps let
\[
    g(D)=t|D|-\dim\operatorname{im}
                 \left(\sum_{x\in D}U_x\longrightarrow B^n/Z\right).
\]
It is increasing and supermodular, since the dimension in the second term is submodular. For \(|D|\le N_0\), this is exactly the intersection dimension with \(Z\) and is at most \(z\).

\smallskip\noindent\emph{A deterministic choice.}
For \(z>0\) choose a set \(D_0\) of size at most \(N_0\) maximizing
\[
                    g(D_0)-2z|D_0|/N_0 .
\]
The empty set gives zero, so \(|D_0|\le N_0/2\). Thus \(D_0\cup S\) is admissible for each active set \(S\), by \eqref{eq:room}. Optimality and supermodularity give
\[
 g(S)\le g(S\cap D_0)+g(S\cup D_0)-g(D_0)
       \le g(S\cap D_0)+2z|S|/N_0.
\]
Order \(D_0\) arbitrarily and let \(m_x\) be the successive increases of \(g\). These are nonnegative and sum to at most \(z\). Adding the elements of \(S\cap D_0\) in the same order, supermodularity bounds their increases by \(m_x\). Therefore
\[
      \sum_S w_Sg(S)\le \big(b_*+2A_*/N_0\big)z .
\]
This proves \eqref{eq:H18} since \(N_0\asymp n/t\). The case \(z=0\) is immediate.

When \(z>n/2\), the centered contribution of the cusp flags is at most \((n-z)B_*/n\), by bounding each intersection by the entire flag space. For all \(z\), the contribution of the moving subspaces in \eqref{eq:H7} is at most \(J_0 L\min(z,n-z)\), by bounding the intersection by \(\min(l,z)\). Thus the total positive defect in \eqref{eq:H7} is at most
\begin{equation}
               C\big(L+b_*+B_*/n\big)\min(z,n-z).\label{eq:H19}
\end{equation}

\smallskip\noindent\emph{Rational auxiliary flags.}
Take a prime \(s\) between \(2n\) and \(4n\). Lift \(2n\) Vandermonde vectors with distinct parameters over \(\F_s\) to integer vectors with entries in \([0,s-1]\). Their rational lines have heights \(O(\log n)=O(\log b)\). Every \(n\) are independent, as seen modulo \(s\), and remain so over \(B\).

Assign each line to a different unused finite place over a prime not dividing \(6a\). Use a single positive weight on the line, adjusted by the local weight \(n_v\) so their total normalized weight is
\[
                  T_*=C' n\big(L+b_*+B_*/n\big)
\]
in \(2n\) equal shares. Any proper \(z\)-dimensional subspace contains at most \(z\) of these lines. Their centered contribution is at most \(-T_*z/(2n)\). Choose a fixed \(C'\) large enough for \eqref{eq:H19}. This verifies \eqref{eq:H7} for all subspaces. At \(z=n\) both contributions are zero.
The extra height term is \(O(T_*\log b)\) and the extra cost of centering is \(O(LlT_*/n)\). The uncentered auxiliary pivots are nonnegative. In particular we may keep the same right side of the local lower bound \eqref{eq:H17}.

\subsection{The final comparison}
Assume Chen's comparison as in \cref{thm:asym}. Combine \eqref{eq:H8}, \eqref{eq:H15} and \eqref{eq:H17}. The negative content term \( -J_0L\sum n_v c_v\) occurs on both sides and cancels. This is the reason for retaining the actual finite minors in \eqref{eq:H15}. Using \(l=mr\), \eqref{eq:H16} and the auxiliary weights gives
\begin{equation}\label{eq:finalcost}
\begin{aligned}
 \mathcal P:=L m t r f h/b
 \ll{}& Lm^2 r(h+\log b)+L^2mr\log(2a)+\mathcal C B_*\\
 &+(B_*+n b_*+nL)\log b+Lmr(B_*/n+b_*+L).
\end{aligned}
\end{equation}
For clarity we divide each term by \(\mathcal P\). We use \(m=b\), \(n\asymp kb^2\), \(h\gg Rb\), \(H_*=fh\), \(L\asymp t/(UD)\), and \(\log b=D^4\).
\begin{center}
\renewcommand{\arraystretch}{1.27}
\begin{tabular}{@{}lll@{}}
\toprule
Term & Bound after division & Reason for decay\\
\midrule
Evaluation heights & \(mb/(tf)\) & \(\ll1/D\)\\
Spectral error & \(b\log(2a)/(UDfh)\) & \(\ll D^3/(UfR)\)\\
Cusp heights & \(D\mathcal C/m\) & \(\ll(\log D)/D\)\\
\(B_*\log b\) & \(D\log b/m\) & \(=D^5/b\)\\
\(nb_*\log b\) & \(n D\log b/(mtbf)\) & \(\ll k D^4/b^2\)\\
\(nL\log b\) & \(nb\log b/(mtrfh)\) & \(\ll k D^3/(brR)\)\\
Centering \(B_*/n\) & \(tr/(Un)\) & \eqref{eq:room}\\
Centering \(b_*\) & \(r/(bUf)\) & \(\ll(\log D)^2/R\)\\
Centering \(L\) & \(b/(UDfh)\) & \(\ll1/(UDfR)\)\\
\bottomrule
\end{tabular}
\end{center}
Every bound tends to zero by \(k\le b\), \(R\gg D^4\), \(r\ge1\) and \(1/(Uf)\ll(\log D)/\sqrt U\). This contradicts \eqref{eq:finalcost}. We have proved \(T_{\rm pole}(d)=o(d\log d)\) under the stated comparison, completing the proof of \cref{thm:asym}. \hfill\(\square\)

\subsection{How much comparison is needed?}\label{sec:alternative}
There is a weaker sufficient input involving only ordinary matrices. This also specifies what a different comparison theorem would have to supply for this proof.

At a flagged place take the saturated basis \(Y\) in the proof of \cref{lem:localpivot}, now at \(u=1\), with shifted valuations \(\gamma_{v,j}\). These numbers, counted with multiplicity, are intrinsic. The sum of the smallest \(i\) is the minimum shifted valuation among the \(i\)-row minors of a saturated basis, by orthogonality and invariance under integral row operations. Define
\[
 \Gamma_v=\sum_{j=1}^{l}(\gamma_{v,j}-L\log q)_+,\qquad
 \mathcal B=L\mathcal H(W)+\sum_v n_v S_v+
 L^2l\log(2a)+\frac{Ll}{n}\sum_v n_v B_v^* ,
\]
where \(x_+=\max(x,0)\). Use all the flags, including the auxiliary lines.

\begin{proposition}\label[proposition]{prop:weak}
For \eqref{eq:all} it suffices to have, just for the data constructed in
\cref{sec:jetsmod,sec:endpole} satisfying \eqref{eq:H7},
\begin{equation}\label{eq:weak}
 L\sum_v n_v\Gamma_v\ \ll\ C_b\,\mathcal B,\qquad
 1\le C_b=o\!\left(\frac{D}{(\log D)^2}\right).
\end{equation}
In particular a loss \(C_b=(\log n)^\alpha\) for any fixed \(0\le\alpha<1/4\) is permissible. The comparison \eqref{eq:H8} implies \eqref{eq:weak} with \(C_b=1\).
\end{proposition}

\begin{proof}
At \(u=1\) the exterior product argument of \cref{lem:localpivot} gives
\(\Gamma_v\ge\sum_{\rm selected}g_j-c_v-s_v^*L\log q\).
Thus the proof of \eqref{eq:H17} gives the same lower bound for
\(L\sum_v n_v\Gamma_v\) with \(J_0\) omitted. After applying \eqref{eq:weak}, combine the content term on the right with the height term using
\[
 C_b\mathcal H(W)+\sum_v n_v c_v
 \le C_b\Big(\mathcal H(W)+\sum_v n_v c_v\Big).
\]
Now \eqref{eq:H15} applies. The right side of \eqref{eq:finalcost} gains at most a factor \(O(C_b)\). Every entry in the table is \(O((\log D)^2/D)\), including \eqref{eq:room}. This still gives a contradiction. Since \(\log n\asymp\log b\), the stated power loss is allowed.

Conversely, select in \(Y\) just the rows with \(\gamma_{v,j}>L\log q\). Its content is zero. Taking \(g_j=\gamma_{v,j}\) in \eqref{eq:H9} gives
\(D_v^+\ge J_0 L\Gamma_v\). Hence \eqref{eq:H8} suffices.
\end{proof}

\smallskip\noindent\emph{Relation to arithmetic tensor comparison.}
The order vector here has \(l\) entries \(L\) and \(n-l\) entries zero, with \(0<l<n\) and \(n\to\infty\). It is not the arithmetic progression of a single nonscalar binary symmetric power. A decomposition at each individual place would still need compatibility across the different flags. See \cite[\S1.1]{Chen}.

One can give a precise sufficient condition for an approach via \cite[Paper~I, Theorem~2.2, p.~15]{ATC}. For each fixed set of data with some \(\Gamma_v>0\), suppose one can find a nonzero tensor \(T\) over \(B\), sites and an admissible price as in that theorem, and a scale \(\rho>0\), with
\[
 h(T)\ll \rho C_b\mathcal B,\qquad a_v=\rho L\Gamma_v
                    \quad(\Gamma_v>0).
\]
Suppose further that for arbitrarily large common integers \(N\) there are, at each such \(v\), tensors over \(B\) approximating \(T^{\otimes N}\) with relative error at most \(\exp(-Na_v)\) and with price at least \(N\delta\) below that of \(T^{\otimes N}\), for some \(\delta>0\) independent of \(N\). The theorem then gives
\(\rho L\sum_v n_v\Gamma_v\le h(T)\), which proves \eqref{eq:weak}. The constants in the height bound must be uniform in the data. The scale and \(\delta\) may depend on the data.

The estimates for the minors in this article do not construct these approximations or prove the price drop. The results on ranks and specialization of section maps in \cite[Papers~VII.A and VII.B, Theorem~1.1 in each]{ATC}, on automorphic zeros and temperedness in \cite[Paper~VII]{ATC}, and on Selmer dimensions in \cite[Papers~XI and XII]{ATC} leave this step open in the present argument. No result from that series is used in the proof of \cref{thm:asym}.

\section{The explicit bound and the marked field}\label{sec:quad}
We turn to \cref{thm:main}. From here on all objects are chosen afresh except for the local height notation of \cref{sec:heat}. In particular \(R\) will denote the size of a determinant.

\subsection{Small degrees and the two inequalities}
For degrees six through nine we use \cite[\S1, (1)--(4) and Theorem~1.1, pp.~2--3]{Naj}. The respective maximum orders in the four lists are \(48,40,50,52\). For degrees one, two and three, extend the field to degree six, and for degree four extend it to degree eight. The original torsion group embeds into the new one. For degree five, \cite[(1) and Theorem~1.1, p.~2]{Naj5} gives a maximum of \(36\). The infinite families are classified in \cite[Theorem~1.1]{DS}. These quoted results, including the recent preprints, are treated as inputs. No separate Riemann hypothesis is used.

Suppose that a counterexample to the uniform bound exists. Take one with the smallest possible degree \(d\) and write
\begin{equation}\label{eq:large}
 G=E(K)_{\tor},\quad M=|G|,\quad x=\sqrt M>7d,\quad d\ge10 .
\end{equation}
Put \(j=j(E)\), \(h_j=h(j)\) for the absolute logarithmic height, and write \(\hinf\) for its contribution at infinity. We show in \cref{prop:h} that \(h_j>0.56x^3/d\) and \(\hinf<3.46d h_j/M\).

The spectral argument in \cref{sec:spec} bounds from below a sum \(\cE\) of local losses at the second reading. Seven additional marks contribute first readings. Their orders of contact at \(0,1,\infty\) compensate for the cost of the flag heights. We obtain
\[
 0.0655h_j<\cE+1.5\hinf+40 .
\]
At the finite places, \cref{sec:ram} expresses the main part of \(\cE\) in terms of pairs of embeddings in one inertia orbit. At a pole the loss is quadratic in the inverse pole order. We need the same pairs of embeddings to control the pole contribution and the different at places of good reduction.

The geometric argument in \cref{sec:descent,sec:rig} provides a nonsingular interpolation matrix of jets for each relevant pair. At a pole a possible isogeny obstruction is removed by descending a marked quotient to a smaller field. The determinant estimates of \cref{sec:diag,sec:interp,sec:jets} give
\[
 \cE+1.5\hinf+40<0.0652h_j .
\]
\subsection{The marked field}
The group \(G\) has at most two invariant factors, so it contains a point \(P_0\) of order at least \(\sqrt M>70\). In a short Weierstrass equation over \(K\) with coordinates \(X,Y\), put
\[
 X_0=X(P_0),\qquad
 z=\frac{X-X_0}{X(2P_0)-X_0},\qquad y=\frac{Y}{Y(P_0)} .
\]
Both denominators are nonzero by the order of \(P_0\). With this normalization,
\begin{equation}\label{eq:model}
 E:\quad y^2=A z^3+B z^2+C z+1,\qquad
 P_0=(0,1),\qquad z(2P_0)=1.
\end{equation}
In two cubic models with completed square, an isomorphism preserving the origin relates the abscissas by an affine map and the ordinates by a nonzero scalar. This follows from the even and odd parts of the spaces of functions with poles bounded by \(2O\) and \(3O\). The normalized coordinates are therefore intrinsic to the marked pair. Define
\[
 F=\Q\bigl(A,B,C,z(P),y(P)\mid P\in G\setminus\{O\}\bigr)\subseteq K,
 \quad n=[F:\Q]\le d,\qquad F'=F(E[2]).
\]
The marked model over \(F\) contains a subgroup of size \(M\), so minimality gives \(F=K\) and \(n=d\). The same reasoning applies to any subgroup on any curve over a smaller field if its size exceeds \(49\) times the square of that degree. The extension \(F'/F\) is Galois of degree dividing \(6\). Let \(L\) be the normal closure of \(F'\) over \(\Q\).

We use a finite place \(v\) of \(F\), \(v'\) of \(F'\), and \(w\) of \(L\) when distinguishing these fields. Absolute values extend those of \(\Q\), and \(\omega_v=[F_v:\Q_{p(v)}]/n\) with \(\Q_\infty=\R\). Use \(\omega'_{v'}\) and \(\eta_w\) for the corresponding weights on \(F'\) and \(L\). They add under extension. At \(v\mid p\) let \(e_v,f_v\) be the ramification index and residue degree, \(q_v=p^{f_v}\), and \(\ord_v\) the valuation with value group \(\Z\). Thus \(-\log|t|_v=(\ord_v(t)/e_v)\log p\).

\begin{lemma}\label[lemma]{lem:model}
If \(p\nmid 2M\) and \(|j(E)|_v\le1\), the coefficients of \eqref{eq:model} are integral, \(A\) is a unit, the cubic has unit discriminant and every nonzero point of \(G\) has integral affine coordinates. Moreover \(F'/F\) is unramified at \(v\).
\end{lemma}
\begin{proof}
The curve acquires good reduction over a finite extension since \(j(E)\) is integral \cite[VII, \S5]{AEC}. Over this extension take a good Weierstrass equation and complete the square, permissible since \(p\ne2\). Reduction on \(M\)-torsion is injective \cite[VII, Proposition~3.1]{AEC}. Thus the nonzero marked points reduce away from \(O\), the ordinate of \(P_0\) is a unit, and the abscissas of \(P_0\) and \(2P_0\) are distinct modulo the maximal ideal. The changes defining \(z,y\) are translations by integral elements and scalings by units. They preserve good reduction and give exactly \eqref{eq:model} by the intrinsic normalization. Integrality and unit conditions descend to \(F_v\). The roots of the cubic are distinct modulo \(v\) and lift over an unramified extension by Hensel's lemma.
\end{proof}

\subsection{A large finite pole}
Recall \(\cA=h_j+6\log M+39\) and \(A_1=(1+1/M)\cA+24\log M\). Since \(M>4900\), \eqref{eq:char} gives, with \(b_v=y_v\),
\[
  \mu_v\le\frac{\pi^2 A_1}{3M}\quad(\nu_v>0),\qquad
  b_v\le\frac{0.525 A_1}{\omega_v M}\quad(v\mid\infty).
\]
Indeed \((\pi/6)\exp(2\pi/(M^3 b_v))<0.525\) for \(b_v\ge\sqrt3/2\).
\begin{proposition}\label[proposition]{prop:h}
Under \eqref{eq:large},
\begin{equation}\label{eq:strong}
 h_j>0.56 x^3/d>3.92x^2,\qquad \hinf<3.46 d h_j/M,\qquad \cA<1.005h_j.
\end{equation}
When \(d=10\) or \(11\), we have the stronger bound \(h_j>0.69x^3/d\).
\end{proposition}
\begin{proof}
Since \(b_v\ge\sqrt3/2\) and \(\omega_v\ge1/d\) at infinity, \eqref{eq:char} gives \(A_1\ge1.64 M/d\). By \cite[Proposition~2.1]{BLP}, \(\bigl||j|_v-\exp(2\pi b_v)\bigr|\le2079\), hence \(h_v\le2\pi b_v+2.31\le10b_v\). Thus \(\hinf\le5.25d A_1/M\) and
\begin{equation}\label{eq:boot}
 \frac{A_1-h_j}{A_1}\le\frac{60\log x+39}{A_1}+\frac1M.
\end{equation}
Using \(x>7d\ge70\), the right side is less than \(0.421\), so \(\hfin>0.568 A_1\). The moment \eqref{eq:moment} and \(\cA\le A_1\) force some \(a_v>0.75x\), since \(0.75^2<0.568\). This is a split Tate place by \eqref{eq:split}.

At a split pole with \(a_v>\alpha x\), \(0<\alpha\le1\), the kernel of \(r_v\) injects into the roots of unity of \(F_v\) via representatives of valuation zero. The prime-to-\(p\) part divides \(q_v-1\), and the \(p\)-part is at most \(p e_v/(p-1)\) by total ramification of local cyclotomic extensions. Since \(1-1/q_v\le f_v(1-1/p)\), we get
\[
 M/a_v\le d q_v,\qquad
 \nu_v\log q_v\ge x\max\{\alpha,7/q_v\}\log q_v\ge\alpha x\log 7 .
\]
The minimum of \((\log q)/q\) on \([2,7]\) is at \(7\). By \eqref{eq:char} we obtain
\(A_1\ge(3\alpha\log7/\pi^2)x^3/d\).
Taking \(\alpha=0.75\) gives \(A_1>0.44x^3/d\). Substitute this into \eqref{eq:boot} to get
\[
 (A_1-h_j)/A_1<0.0285,\qquad
 \hfin/A_1>1-0.0285-5.25/490>0.98^2.
\]
Repeating the moment argument gives a pole with \(a_v>0.98x\). Taking \(\alpha=0.98\) now gives \(h_j>0.971(3\cdot0.98\log7/\pi^2)x^3/d>0.56x^3/d\).

If \(d=10,11\), one can replace \(\log 7\) by \(\log11\) in this last bound. Indeed for each prime power \(q_v<11\) the following upper bound \(B(q_v)\) for \(M/a_v\) follows by multiplying \(q_v-1\) by the largest power of \(p\) at most \(p\lfloor11/f_v\rfloor/(p-1)\).
\[
\begin{array}{c|rrrrrrr}
q_v &2&3&4&5&7&8&9\\ \hline
B(q_v)&16&18&24&20&42&28&24
\end{array}
\]
Each entry satisfies \(70\log q_v/B(q_v)>0.98\log11\), so \(\nu_v\log q_v\ge x^2\log q_v/B(q_v)>0.98x\log11\). For \(q_v\ge11\) use \(\nu_v\ge a_v>0.98x\) directly. This proves the stronger estimate.

Finally \(\hinf\le2\pi\cdot0.525 d A_1/M+2.31\), so \(M\hinf/(d h_j)\le2\pi\cdot0.525/0.971+2.31/(0.56x)<3.46\). The last assertion of \eqref{eq:strong} follows from \((12\log x+39)/(3.92x^2)<0.005\) for \(x\ge70\).
\end{proof}

\section[The spectral test]{A spectral test with eight marks}\label{sec:spec}
Let \(\lambda\in F'\setminus\{0,1\}\) be a Legendre parameter, obtained by ordering the three roots of the cubic in \eqref{eq:model} and taking the ratio of two root differences with a common initial root. We only need the identity
\[
 j=256\frac{(1-\lambda+\lambda^2)^3}{\lambda^2(1-\lambda)^2}.
\]
For \(v'\mid v\mid p\), put \(\nu=-\log|\cdot|_{v'}\) and
\[
 c_{v'}=\max\{0,\nu(\lambda),\nu(1-\lambda),-\nu(\lambda)\},
 \qquad X_*=\sum_{v'\nmid\infty}\omega'_{v'}c_{v'} .
\]
Here \(c_{v'}\) is positive just at reduction to \(0,1,\infty\). The formula for \(j\) gives
\begin{equation}\label{eq:contact}
 2c_{v'}\ge h_v,\qquad 2c_{v'}=h_v\ \ (p\ne2),\qquad
 X_*\ge (h_j-\hinf)/2 .
\end{equation}
In fact at a positive contact with \(0\) or \(1\) the quadratic is a unit, while at \(\infty\) it has norm \(|\lambda|_{v'}^2\). The factor \(256\) can reduce the positive logarithm only over \(2\).

We record the height comparison
\begin{equation}\label{eq:hcomp}
 h(\lambda)\le h_j/6+(16\log2)/6 .
\end{equation}
Write \(U=256(1-\lambda+\lambda^2)^3,\ V=\lambda^2(1-\lambda)^2\) and \(R=\max(1,|\lambda|_{v'})\). At a finite place, \(\max(|U|_{v'},|V|_{v'})\ge |256|_{v'} R^6\). This follows from the cases above and the fact that \(V\) is a unit when both \(\lambda\) and \(1-\lambda\) are units. At infinity the maximum is at least \(R^6/256\). For \(|\lambda|\ge2\) use \(|1-\lambda+\lambda^2|\ge|\lambda|^2/4\). For \(|\lambda|\le2\) at least one of \(|1-\lambda+\lambda^2|\), \(|\lambda(1-\lambda)|\) is at least \(1/2\). Summing the bounds for the projective height of \([U:V]\) proves \eqref{eq:hcomp}.

\subsection{Metric and flags}
Use the metric given by a real determinant-one matrix with Gram matrix
\[
 \frac1{\sqrt3}\begin{pmatrix}2&-1\\-1&2\end{pmatrix}
\]
on row vectors, and the maximum norm at finite places. Write \(\hhex\) for this projective height. The three lines \([1:0],[0:1],[1:1]\) have the same height \(b_0=\tfrac12\log(2/\sqrt3)\). For the mark \(P=[\lambda:1]\), the squared archimedean norm is at most \(2\sqrt3\,R^2\), so
\begin{equation}\label{eq:mark}
 \hhex(P)\le h(\lambda)+\tfrac14\log12\le h_j/6+3 .
\end{equation}

At \(w\mid v'\) put \(\kappa_w=2c_{v'}/3\). Use the following two rows of a unimodular integer matrix, with primitive representative \(\lambda_w=\alpha_w+t\beta_w\) of \(P\).
\[
\begin{array}{lcccc}
 \toprule
 \text{Condition}&\alpha_w&\beta_w&t&\lambda_w\\
 \midrule
 |\lambda|_{v'}>1 &(1,0)&(0,1)&1/\lambda&(1,1/\lambda)\\
 |1-\lambda|_{v'}<1 &(1,1)&(1,0)&\lambda-1&(\lambda,1)\\
 \text{Otherwise}&(0,1)&(1,0)&\lambda&(\lambda,1)\\
 \bottomrule
\end{array}
\]
Thus \(\nu(t)=c_{v'}\). 
\subsection{Rational maps at three targets}
For \(0\le i\le7\) put \(k_i=2i+1,\ m_i=3i+1\). We construct a pair of integral forms \(P_i,Q_i\) of degree \(m_i\) with no common zero on \(\PP^1\) such that
\begin{equation}\label{eq:rammap}
 X^{k_i}\mid P_i,\qquad Y^{k_i}\mid Q_i,\qquad (X-Y)^{k_i}\mid P_i-Q_i .
\end{equation}
For this paragraph write \(m=m_i,\ k=k_i\). Form
\[
 S=\{0,\ldots,i\}\cup\{k,\ldots,m\},\quad
 c_j=\frac{m!}{\prod_{l\in S,\ l\ne j}(j-l)}\quad(j\in S).
\]
These are integers since the omitted factors can be restored to give \((-1)^{m-j}j!(m-j)!\). Divide all \(c_j\) by their common positive gcd. Set
\[
 P_i(X,Y)=\sum_{j\ge k}c_j X^jY^{m-j},\qquad
 Q_i(X,Y)=-\sum_{j\le i}c_j X^jY^{m-j}.
\]
As \(|S|=k+1\), the leading coefficient in Lagrange interpolation of each polynomial of degree less than \(k\) on \(S\) vanishes. Applying this to falling factorials shows that the first \(k\) Taylor coefficients of \(P_i(z,1)-Q_i(z,1)\) at \(1\) vanish, proving \eqref{eq:rammap}, with integral quotients by monic division. In the affine coordinate the nonzero polynomial \(P_i'Q_i-P_iQ_i'\) has degree \(4i\) and is divisible by \(z^{2i}(z-1)^{2i}\). A common zero away from \(0,1\) would contradict this factorization. At \(1\) a common zero would imply order at least \(k\) in the Wronskian by writing \(P_i=(P_i-Q_i)+Q_i\). The endpoint coefficients exclude \(0,\infty\).

Let \(P^{(i)}=[P_i(\lambda,1):Q_i(\lambda,1)]\), so \(P^{(0)}=P\). At \(v'\) evaluate the forms on the primitive row in the flag table and let \(l_{v',i}\ge0\) be the smaller valuation of the outputs. In particular \(l_{v',0}=0\). Direct substitution in the coefficient formula gives the common sums of absolute coefficients of \(P_i,Q_i\), for \(i=0,\ldots,7\), as
\[
 1,\ 3,\ 16,\ 21,\ 768,\ 429,\ 8192,\ 12597 .
\]
Writing these sums as \(C_i\), we have \(\log(2C_i)\le m_i\). The norm of the two archimedean outputs is at most \(2 C_i\max(1,|\lambda|)^{m_i}\). The exact finite contribution at \(v'\) is \(m_i\log^+|\lambda|_{v'}-l_{v',i}\). Thus \eqref{eq:hcomp} gives
\begin{equation}\label{eq:markcost}
 \hhex(P^{(i)})\le m_i(h_j/6+3)-\sum_{v'\nmid\infty}\omega'_{v'}l_{v',i}.
\end{equation}

\subsection{Intervals and the external inequality}
Put \(I_i=[m_i,m_i+1)\). Use \(P^{(i)}\) on \(I_i\), and define
\begin{equation}\label{eq:profile}
 I=I_0,\quad J=[4/3,5/3),\quad
 a=\ind_J+\sum_{i=0}^7\ind_{I_i},\quad
 \dee R(u)=\frac{\dee u}{u^2},\quad r=R(J)=\frac3{20}.
\end{equation}
The only second reading occurs on \(J\subset I_0\). The total mark mass is \(\int a\,\dee R<0.75\). Assign mass \(\eta_w\kappa_w\) to each flag line, and distribute each mark's mass evenly over its conjugates. Each flag line has mass at most \(\tfrac23(h(\lambda)+\log2)\) from the flags alone by the product formula applied to \(\lambda,\lambda^{-1},(1-\lambda)^{-1}\). Even adding all mark mass to one such line gives less than \(X_*/3\), by \eqref{eq:strong}, \eqref{eq:contact} and \eqref{eq:hcomp}. Since the flags alone have total mass \(2X_*/3\), stability holds even if marks coincide with each other or with flags. The field \(L\) is finite Galois and the flag weights have finite support.

For \(w\mid p\) write an active frequency as \(z=p^k u\), \(1\le u<p\). Denote by \(D_w^0\) the integrated sum of minimum valuations of the successive readings, before the contact subtraction, as in \cite[(2.2), p.~8, and Lemma~2.2, p.~10]{ASH}. Each reading at \(z\) is integrated with \(p^{-k}\dee R(u)=\dee R(z)\). With \(R_i=R(I_i)\), the spectral theorem \cite[Theorem~2.1]{ASH} gives
\begin{equation}\label{eq:ASH}
 \sum_w^{\mathrm{fin}}\eta_w D_w^0
 \le\tfrac23 b_0 X_*+\sum_{i=0}^7R_i\,\hhex(P^{(i)})+
 r\,\hhex(P)+2 .
\end{equation}
We verify the numerical correction, which is half the sum of the forms \(C_P,D_P\) in \cite[(2.3)--(2.4)]{ASH} and the contact terms
\[
 C_p^0=(\log p)\sum_{k\ge1}\int a(z)a(z/p^k)\,\dee R(z).
\]
Only \(I_i\) with \(i>0\) contribute as the upper frequency. With \(\psi(t)=\log\operatorname{lcm}(1,\ldots,\lfloor t\rfloor)\), we have
\[
 \sum_p C_p^0\le2\sum_{i=1}^7 R_i\psi(m_i+1)
 \le2\sum_{i=1}^7 1/m_i<1.5 .
\]
Here \(\psi(t)\le t\) at the seven integers \(5,8,11,14,17,20,23\), by factoring the least common multiples.

For \(C_P\) split \(I_0\) at the two endpoints of \(J\). The diagonal contribution on a piece of endpoint ratio \(t\) and order \(a_0\) is half its \(R\)-measure times \(a_0^2(\mathcal H(t)-\gamma-\log(2\pi))\), where \(\mathcal H(t)=t\log t/(t-1)-\log(t-1)\) decreases for \(t>1\). On the three pieces of \(I_0\) the ratios are at least \(6/5\), and on the other intervals at least \(23/22\). The factors in parentheses are at most \(0.4\) and \(1.8\), respectively. Since \(\int_{I_0}a^2\,\dee R=1/2+3r\) and \(\sum_{i>0}R_i<0.1\), the diagonal contribution is at most \(0.30\). Cross terms inside \(I_0\) are nonpositive. Distinct intervals \(I_i\) are separated by at least two. Writing \(\dee B(u)=\dee u/u\), the \(a\,\dee B\)-masses on \(I_0\) and its complement are less than \(1\) and \(0.7\). Hence the remaining cross terms, with kernel \(1/(2|u-u'|)\) over unordered pairs of intervals, total at most \((0.7+0.7^2/2)/4<0.24\). The reflection form is at most \(1.7^2/8<0.37\) by \(u+u'\ge2\), with either sign. These bounds give \eqref{eq:ASH}.

\subsection{The first derivative of the algebraic lift}
Fix \(w\mid v'\mid p\) and use compatible embeddings into \(\CP\). Write \(\nu(p)=\log p\). As in \cite[\S2.1]{ASH}, take the Witt ring \(A_{\inf}=W(\cO_{\CP}^{\flat})\), Fontaine's surjection \(\theta:A_{\inf}\to\cO_{\CP}\), and \(\xi=p-\langle p\rangle\) generating its kernel. A bracket \(\langle t\rangle\) denotes a multiplicative lift made from a compatible system of roots. For the rest of this section put
\[
 A_*=A_{\inf},\qquad B_b=A_*[1/p]/(\xi^b),\qquad b=1,2 .
\]
Nonzero brackets are units in \(B_b\), since their images in \(B_1=\CP\) are nonzero. For \(a_0\in(\log p)\Q\) use \(T_{a_0}\) for a bracket of valuation \(a_0\), allowing inverses. Products of brackets and inverse brackets of nonnegative total valuation lie in \(A_*\) by division in the tilt. For an algebraic element \(t\) write \(\widetilde t\) for its algebraic lift to \(B_2\). It is the unique lift of the given embedding as a \(\Q_p\)-algebra map, by simple-root lifting across the square-zero ideal \((\xi)\). It commutes with restriction to subfields.

Let \(e'=e_{v'}\) and \(d'=\ord_{v'}(\dd_{F'_{v'}/\Q_p})\). Define
\begin{equation}\label{eq:U}
 D_{v'}=\frac{d'}{e'}\log p,\qquad
 U_{v'}=D_{v'}+\ind_{\{c_{v'}>0\}}\frac{\log p}{e'} .
\end{equation}
\begin{lemma}\label[lemma]{lem:lift}
For the element \(t\) of the table there is a bracket with
\[
 \widetilde t=\langle t\rangle(1+\xi Z),\qquad
 Z\in B_2,\qquad \nu(\theta Z)\ge-U_{v'} .
\]
\end{lemma}
\begin{proof}
Put \(K_1=F'_{v'}\), and take a uniformizer \(\pi\) over the maximal unramified subfield \(K_0\). The integer ring of \(K_0\) lifts to \(A_*\) by Witt vectors of its residue field, compatibly with the algebraic lift \cite[\S2.2]{ASH}. Lift the coefficients of the minimal polynomial \(f\) of \(\pi\) in this way. Since \(\cO_{K_1}=\cO_{K_0}[\pi]\), the derivative and transitivity formulas for the different give \(\nu(f'(\pi))=D_{v'}\) \cite[Propositions~12.23, 12.27]{Diff}.

For \(u_0=\langle\pi\rangle\), write \(f(u_0)=\xi y_0\) in \(A_*\). Then
\[
 \widetilde\pi=u_0-\xi y_0/f'(u_0)\quad\text{in } B_2 .
\]
The coefficient of \(\xi\) evaluates to an element of valuation at least \(-D_{v'}\). For an integral \(z=g(\pi)\), expanding \(g\) shows that \(\widetilde z-g(u_0)\) has the same bound on the evaluated coefficient. Also \(g(u_0)-\langle z\rangle\in\xi A_*\), so \(\widetilde z-\langle z\rangle\) satisfies this bound. For a unit \(z\), dividing by its bracket leaves the bound unchanged. For \(\pi\) the division costs \((\log p)/e'\). Write \(t=\pi^k z\) with \(z\) a unit, \(k\ge0\), and use \(\langle t\rangle=\langle\pi\rangle^k\langle z\rangle\). Since \(\xi^2=0\), the relative coefficients add, with the one for \(\pi\) multiplied by the integer \(k\). This proves the lemma, including the case \(k=0\).
\end{proof}

\subsection{The loss at the second reading}
First consider the slot of index zero alone at \(u\in I\), before imposing conditions from other slots. Set \(c=c_{v'}\), \(U=U_{v'}\), \(D=u\kappa_w/2=uc/3\). For \(D\) in the value group the input lattice consists of columns \(Y\) satisfying
\[
 \alpha_wY=T_D a_1,\qquad \beta_wY=T_{-D}a_2,\qquad a_i\in A_* .
\]
The flag matrix is unimodular, so these equations allow arbitrary \(a_i\) and only require inversion of nonzero brackets. The first reading is the evaluation of
\[
 Z_Y=\widetilde{\lambda}_wY=T_D a_1+\widetilde t\,T_{-D}a_2.
\]
When \(u\in J\), the second reading on the kernel of the first is \(\theta(Z_Y/\xi)\) in \(B_2\). Division is well defined after evaluation since the annihilator of \(\xi\) in \(B_2\) is \(\xi B_2\). Let \(\rho_i(u)\) be the minimum valuation of each nonzero output, with the preceding kernel condition for \(i=1\). These minima extend continuously to real shifts by \cite[Lemma~2.2]{ASH}.

\begin{lemma}\label[lemma]{lem:pivot}
Write \(g(u)=\min(u/3,1-u/3)\) and \(a_+=\max(a,0)\). Then
\begin{align}
 \rho_0(u)&=c g(u) &&(u\in I),\nonumber\\
 \rho_1(u)&\ge c g(u)-\bigl(U-c|1-2u/3|\bigr)_+ &&(u\in J).\label{eq:tri}
\end{align}
\end{lemma}
\begin{proof}
For a shift in the value group the two coefficients of \(Z_Y\) have evaluated valuations \(D,c-D\), giving the first formula. Factor out the coefficient \(K_*\) of smaller valuation, breaking ties arbitrarily. Then
\[
 Z_Y=K_*(a_i+q a_j),\qquad
 q=q_0(1\pm\xi Z),\qquad
 \nu(\theta q_0)=\rho=|c-2D|.
\]
Here \(q_0\) is the corresponding quotient with \(\widetilde t\) replaced by its bracket in \cref{lem:lift}. It belongs to \(A_*\) because its bracket valuation is nonnegative. The minus sign occurs for the inverse ratio since \(\xi^2=0\).

If the first reading is zero, \(a_i+q_0a_j\in\ker\theta=\xi A_*\). Write it as \(\xi b\) with \(b\in A_*\). The next reading equals
\[
 \theta(K_*)\bigl(\theta b\pm\theta(q_0)\theta(Z)\theta(a_j)\bigr).
\]
Its valuation is at least \(\min(D,c-D)+\min(0,\rho-U)\), proving \eqref{eq:tri}. We factored the full lifted coefficient, so its derivative produces no additional term. Continuity proves the assertion for every \(u\).
\end{proof}

Define the mean loss and its sum by
\begin{equation}\label{eq:E}
 B_{v'}=\frac1r\int_J\bigl(U_{v'}-c_{v'}|1-2u/3|\bigr)_+\,\frac{\dee u}{u^2},
 \qquad \cE=\sum_{v'\nmid\infty}\omega'_{v'} B_{v'}.
\end{equation}
At \(c_{v'}=0\) this is \(D_{v'}\). At \(c=c_{v'}>0\),
\begin{equation}\label{eq:saving}
 B_{v'}\le\min\left(U_{v'},\frac{45}{8}\frac{U_{v'}^2}{c}\right).
\end{equation}
Indeed \(u^{-2}\le(3/4)^2\) on \(J\), and the integral of \((U-c|1-2u/3|)_+\) over the entire real line with respect to \(\dee u\) is \(3U^2/(2c)\). Division by \(r=3/20\) gives the stated coefficient. The factor \(1/c\) in this bound is needed at the poles.

\subsection{All slots and the height lower bound}
\begin{proposition}\label[proposition]{prop:spec}
Under the assumptions of \cref{thm:main} and \eqref{eq:large},
\begin{equation}\label{eq:lower}
 0.0655 h_j<\cE+1.5\hinf+40 .
\end{equation}
\end{proposition}
\begin{proof}
Define \(g_i(z)=\min(z/3,k_i-z/3)\), so that \(g_0=g\). At frequency \(z=p^k u\in I_i\) with \(i>0\), the value of the only reading is taken under \(\theta\varphi^k\), where \(\varphi\) is Witt Frobenius. The two shifts in the flag basis become \(\pm p^ku\kappa_w/2=\pm zc/3\). In the flag basis, before normalization, the coefficient of \(\alpha_w\) in the image row is integral and the coefficient of \(\beta_w\) has valuation at least \(k_i c\) by \eqref{eq:rammap}. For the middle row of the table this second coefficient is the difference of the two outputs. Thus the minimum is at least \(g_i(z)c-l_{v',i}\). This applies also if a coefficient vanishes. Earlier conditions from other slots only restrict the common lattice further and cannot lower any minimum. The same argument preserves the estimates on \(I_0\) by first reading its layers in order. The contact cost of using a common lattice has already been included in \eqref{eq:ASH}.

Set
\[
 G_*=\int_J g_0\,\dee R+\sum_{i=0}^7\int_{I_i}g_i\,\dee R,\qquad
 T_*=r+\sum_{i=0}^7m_i R_i=r+\sum_{i=0}^7\frac1{m_i+1}.
\]
Integrating the bounds with the change of variable above, summing over places and using \eqref{eq:markcost} in \eqref{eq:ASH}, the contributions \(\sum_i R_i\sum_{v'}\omega'_{v'}l_{v',i}\) cancel exactly. We obtain
\[
 (G_*-2b_0/3)X_*\le T_*(h_j/6+3)+2+r\cE.
\]
For an interval \([a_1,a_2)\) about \(3k_i/2\) the integral of \(g_i\) is
\[
 \frac13\log\frac{(3k_i/2)^2}{a_1a_2}+\frac23-\frac{k_i}{a_2}.
\]
This gives \(0.49747834<G_*<0.49747835\) and \(1.28963<T_*<1.28964\). More precisely,
\[
 \frac{G_*-2b_0/3}{2r}<1.499,\qquad
 \frac{G_*-2b_0/3}{2r}-\frac{T_*}{6r}>0.065505 .
\]
These strict inequalities can be checked with rational arithmetic by using
\(\log y=2\sum_{k\ge0}z^{2k+1}/(2k+1)\), \(z=(y-1)/(y+1)\), for the displayed ratios and \(4/3\) in \(b_0=\tfrac14\log(4/3)\). After \(k=7\) the remainder is at most \(2z^{17}/(17(1-z^2))\). Use \eqref{eq:contact} and \((3T_*+2)/r<40\) to conclude.
\end{proof}

\section[The finite places]{The finite places and simultaneous gains}\label{sec:ram}
Let \(\cB\) be the rational primes \(p\le0.67x\) or \(p\mid M\). For \(p\notin\cB\) both \(F_v/\Q_p\) and \(F'_{v'}/\Q_p\) are tame since \(p>d\) and \([F':F]\mid6\). Split \(\cE\) into the contributions from \(\cB\), from the poles outside \(\cB\), and from the remaining places.

\subsection{Small primes and primes dividing the group order}
The estimate \(d'\le e'-1+e'\ord_p(e')\) of \cite[Theorem~12.26]{Diff} gives \(B_{v'}\le(1+\ord_p(e'))\log p\). As \(e'=e_v e(v'/v)\) and \(e(v'/v)\mid6\), the extra terms beyond \(\log p\) contribute at most \(\psi(d)+\log6\) in total. Indeed for a fixed \(p\) the contribution is a weighted average, and \(\ord_p(e_v)\le\lfloor\log d/\log p\rfloor\). Summing the latter bound times \(\log p\) gives \(\psi(d)\).

We use \(\vartheta(y)=\sum_{p\le y}\log p\le\psi(y)\le2y\log2\) for \(y\ge1\). For the last bound, induct at integers. Every prime power in \((m,2m]\) contributes a factor of its prime to \(\binom{2m}m\), and similarly for \((m+1,2m+1]\) and \(\binom{2m+1}m\), by Legendre's formula. Both coefficients are at most \(2^{2m}\), the second by symmetry of the two central terms. This proves the induction with starting value \(\psi(1)=0\). Adding the primes dividing \(M\) costs at most \(\log M=2\log x\). Hence
\begin{equation}\label{eq:bad}
 \cE_{\cB}\le \vartheta(0.67x)+\psi(d)+\log6+2\log x
 \le (1.34x+2d)\log2+\log6+2\log x .
\end{equation}
For \(d=10\) and \(x<79\) we will use the first bound with \(\vartheta(0.67x)\le\vartheta(47)<42\) and \(\psi(10)=\log2520<7.84\), since \(0.67\cdot79<53\).

\subsection{The two terms counted by pairs}
Write
\begin{equation}\label{eq:inputs}
 D_g=\frac1d\sum_{p\notin\cB}\sum_{\substack{v\mid p\\h_v=0}} f_v(e_v-1)\log p,
 \qquad
 D_m=\sum_{\substack{v\mid p,\ p\notin\cB\\h_v>0}}(e_v-1)\mu_v .
\end{equation}
At good places outside \(\cB\), \(c_{v'}=0\) and \(F'/F\) is unramified by \cref{lem:model}, so \(B_{v'}=(1-1/e_v)\log p\). Their contribution equals \(D_g\).

At any pole outside \(\cB\) the Tate splitting extension is unramified. Indeed a ramified quadratic twist would have \(a_v\le2\), and an inertia element acting by inversion would fix at most two elements in the kernel of the retraction, since it fixes the \(M\)-th roots of unity for \(p\nmid M\). This would imply \(M\le4\). Consequently \(a_v\le\nu_v\) also in the nonsplit case. Since \(U_{v'}=\log p\), \(c_{v'}=h_v/2\) and \(h_v=\nu_v\log p/e_v\), \eqref{eq:saving} gives
\[
 \sum_{v'\mid v}\omega'_{v'}B_{v'}\le
 \mu_v\min\left\{\frac{e_v}{\nu_v},\ \frac{45e_v^2}{4\nu_v^2}\right\}.
\]
For \(e\ge2\), completing the square shows
\(e\nu-(e-1)\nu^2/12\le3e^2/(e-1)\le3d^2/(d-1)\).
For \(e=1\) use the second bound and \(45/4<3d^2/(d-1)\). Thus the total satisfies
\begin{equation}\label{eq:poles}
 \cE\le\cE_{\cB}+D_g+\frac{D_m}{12}
       +\frac{3d^2}{d-1}\frac{\cA}{M}
 .
\end{equation}
This follows from \eqref{eq:moment} and \(a_v\le\nu_v\) at each pole outside \(\cB\).

\subsection{Counting inertia orbits}
Let \(\Sigma=\operatorname{Hom}_{\Q}(F,L)\), a set of \(n\) elements. For \(w\mid p\) let \(I_w\) be the inertia group in \(\Gal(L/\Q)\), acting on \(\Sigma\) by composition on the left. If \(\sigma\ne\tau\) are in the same \(I_w\)-orbit, their pullbacks of \(w\) coincide, say at \(v\), and their maps on residue fields agree. Extend both embeddings continuously to \(F_v\to L_w\). We claim that
\begin{equation}\label{eq:cong}
 |\sigma z-\tau z|_w\le p^{-1/e_v}\qquad (z\in\mathcal O_{F_v}).
\end{equation}
To see this, lift the residue of \(z\) to the unique \(z_0\in\cO_{F_v}\) with the same residue satisfying \(z_0^{q_v}=z_0\). This root is simple modulo \(v\). The two images of \(z_0\) in \(L_w\) coincide by uniqueness of that lift. Since \(\ord_v(z-z_0)\ge1\), the two images of \(z-z_0\) have absolute value at most \(p^{-1/e_v}\), as required. The denominator here is the ramification index of the pullback place in \(F\).

For distinct embeddings \(\sigma,\tau\), call \(w\mid p\) matched when \(p\notin\cB\) and \(\sigma,\tau\) are in the same \(I_w\)-orbit. Let \(v\) denote the common pullback and put
\[
 W_g=\sum_{\substack{w\ \mathrm{matched}\\h_v=0}}\eta_w\frac{\log p}{e_v},
 \qquad W_m=\sum_{\substack{w\ \mathrm{matched}\\h_v>0}}\eta_w h_v .
\]
These depend on the ordered pair. We have
\begin{equation}\label{eq:count}
 D_g+\frac{D_m}{12}
 =\frac1d\sum_{\sigma\ne\tau}\left(W_g+\frac{W_m}{12}\right).
\end{equation}
Fix \(p\notin\cB\), \(w\mid p\), and \(v\mid p\). The embeddings inducing \(v\) are identified with the \(\Q_p\)-embeddings of \(F_v\) in \(L_w\). Indeed, completion gives such an embedding, and any local embedding restricts on \(F\) to one of the global conjugates in \(L\) by normality. They form a single orbit of \(\Gal(L_w/\Q_p)\) of size \(e_v f_v\). For one of them, \(\sigma\), the stabilizer in \(I_w\) is the inertia group of \(L_w/\sigma(F_v)\). Its index in \(I_w\) is
\[
 \frac{e(L_w/\Q_p)}{e(L_w/\sigma(F_v))}=e_v .
\]
Thus there are \(f_v\) orbits of size \(e_v\). Consequently the number of ordered distinct pairs in a common orbit above \(v\) is \(f_v e_v(e_v-1)\). For \(W_g\) multiply by \(\log p/(de_v)\), and for \(W_m\) by \(h_v/d\). Since \(\sum_{w\mid p}\eta_w=1\), the two results are exactly the summands of \eqref{eq:inputs}.

\section[Descent at a pole]{Descent of marked curves at a pole}\label{sec:descent}
Fix a matched pair at a pole, and view its two embeddings in \(\overline{\Q}_p\). Let \(\gamma\) be a lift to absolute inertia taking \(\sigma\) to \(\tau\). Write \(E_1=E^\sigma\), \(E_2=E^\tau\). Identify \(E_1\) with a Tate curve of parameter \(q\) and transport this identification by \(\gamma\) to \(E_2\), with parameter \(\gamma q\). This convention includes the nonsplit case. The parameter is determined by the \(j\)-invariant by inversion of the Tate series. The valuations of \(q,\gamma q\) are equal. For \(P\in G\) choose the representative \(z_P\) of \(\sigma P\) with valuation in \([0,\nu(q))\). Thus
\[
 z_P^M=q^{a_P}\quad(a_P\in\Z),\qquad
 \gamma z_P\text{ represents }\tau P .
\]
We recall two facts about Tate uniformization \cite[Ch.~V]{Adv}. After finite extension an isogeny between split Tate curves is induced by \(z\mapsto z^a\) with \(q_1^a=q_2^b\), and has degree \(ab>0\). For clarity, the preimage of its geometric kernel in the multiplicative group is generated by some \(\mu_A\) and an element \(u\) of least positive valuation in that preimage. Write \(q_1=u^B\zeta\), \(\zeta\in\mu_A\). Taking the \(A\)-th power induces the quotient to the Tate curve of parameter \(u^A\), with kernel of order \(AB\). The analytic quotient map is algebraic by proper rigid GAGA \cite{BGR}. The resulting parameter must be \(q_2\) by uniqueness, and the only ambiguity is sign since a pole excludes \(j=0,1728\). This argument also shows that the geometric endomorphism ring at a pole is \(\Z\), by applying it with identical parameters.

\begin{lemma}[No extra change of representatives]\label[lemma]{lem:phase}
If \(u\) is an element of absolute inertia fixing \(q\), then \(u z_P=z_P\) for every \(P\in G\).
\end{lemma}
\begin{proof}
The ratios \(\chi(P)=u z_P/z_P\) lie in \(\mu_M\). They form a character because multiplication of representatives differs from addition by a power of \(q\). Put \(b=|\chi(G)|\), \(G_0=\ker\chi\). Since \(p\nmid M\), inertia fixes \(\mu_M\), and \(u^i z_P=\chi(P)^i z_P\). The \(b\) ordered tuples for \(0\le i<b\) are distinct on the fixed Tate curve. They have at least \(b/2\) isomorphism classes, since origin-preserving automorphisms are just the two signs. Each class occurs through an embedding of \(F\), so \(b\le2d\).

Hence \(|G_0|=M/b>24d\), and \(G_0\) has a point of order greater than three. On \(G_0\) the tuples agree pointwise, excluding a negative sign between any two of them. There are therefore \(b\) distinct embeddings of \(F\) in this list. Normalize the curve as in \eqref{eq:model} with a point of \(G_0\) of order greater than three and retain just the coordinates of \(G_0\). The resulting field \(F_0\) is a subfield of \(F\). The \(b\) embeddings agree on \(F_0\) by intrinsic normalization, so \([F_0:\Q]\le d/b\). But \(M/b>49(d/b)^2\), contradicting minimality if \(b>1\).
\end{proof}

\begin{lemma}[Exclusion of a torsion ratio]\label[lemma]{lem:ratio}
For distinct matched embeddings at a pole, \(\gamma q/q\) cannot be a root of unity of order \(r_0\) prime to \(p\).
\end{lemma}
\begin{proof}
Suppose that \(\gamma q=\zeta q\) with \(\zeta\) of order \(r_0\). Inertia fixes \(\zeta\), so \(\gamma^{r_0}q=q\). Now \((\gamma z_P/z_P)^M=\zeta^{a_P}\), so each ratio lies in \(\mu_{Mr_0}\) and is fixed by inertia. Applying \cref{lem:phase} to \(\gamma^{r_0}\) gives
\[
 (\gamma z_P/z_P)^{r_0}=1 .
\]
When \(r_0=1\) both full marked curves coincide in the common uniformization. Their normalized coordinates then agree, contrary to \(\sigma\ne\tau\).

Choose a prime \(\ell\mid r_0\) and put \(h=\gamma^{r_0/\ell}\). The \(\ell\) curves obtained by applying \(h^i\), \(0\le i<\ell\), have distinct parameters \(\zeta^{i r_0/\ell}q\) and hence distinct \(j\)-invariants. Their cyclic quotients by \(\mu_\ell\), via raising representatives to the \(\ell\)-th power, have the same parameter \(q^\ell\) and the same marked images, since \((h^i z_P)^\ell=z_P^\ell\).

To make the passage from local uniformization to algebraic quotients precise, fix an embedding \(\overline{\Q}\hookrightarrow\overline{\Q}_p\) inducing the chosen place. Local inertia restricts to automorphisms of the algebraic numbers. Each cyclic kernel consists of algebraic torsion points. Transport the algebraic quotient map and the marked images together, then use intrinsic normalization on the target. Equality of the local marked quotients gives equality of those algebraic coordinates. This argument does not require the Tate parameter to be algebraic over \(\Q\).

It remains to descend the quotient kernel. Consider the geometric graph of cyclic \(\ell\)-isogenies in the component of \(E_1\), with vertices up to isomorphism and opposite edges given by dual isogenies. This component is a tree. Indeed a path without immediate reversal composes to an isogeny with cyclic kernel. Inductively, for a cyclic composite the image of the source \(\ell\)-torsion is the kernel of the dual of the last edge, and the next kernel is different from this line. Thus the new kernel still does not contain the full \(\ell\)-torsion. A reduced cycle would yield a nontrivial cyclic self-isogeny, impossible for a curve with endomorphism ring \(\Z\). This also excludes loops and multiple edges. These statements concern geometric isogenies of algebraic curves, since cyclic kernels consist of algebraic torsion points.

Take all conjugates of \(E_1\) in this component. They form a finite set on which the stabilizer of the component in the absolute Galois group of \(\Q\) acts transitively. In fact any Galois element carrying one vertex of this set to another preserves the component. The finite convex hull has a canonical center, a vertex or an edge midpoint, so these conjugate vertices are equidistant from it. Two of the \(\ell\) displayed vertices are at distance two with their common quotient between them. Their paths toward the center must therefore start with the edge to this quotient. In particular the edge from \(E_1\) is invariant under the Galois group of \(\sigma F\). The cyclic kernel is unique for this edge, so the quotient is defined over \(\sigma F\).

Transporting back gives a quotient over \(F\) carrying the image of \(G\), of size at least \(M/\ell\). Since the \(\ell\) distinct conjugates imply \(\ell\le d\), this image contains a point of order greater than three. Normalize the marked quotient with such a point. Its coefficients and marked coordinates generate a subfield of \(F\) on which the \(\ell\) embeddings agree, by the common Tate description above. Its degree is at most \(d/\ell\), and \(M/\ell>49(d/\ell)^2\). This contradicts minimality.
\end{proof}

\section[Jet interpolation]{Rigidity and interpolation with jets}\label{sec:rig}
For the rest of the proof fix an ordered pair \(\sigma\ne\tau\) with at least one matched place. Write
\[
 E_1=E^\sigma,\quad E_2=E^\tau,\quad
 \Gamma=\{(\sigma P,\tau P):P\in G\},\qquad
 D_0=E_1\times\{O\}+\{O\}\times E_2.
\]
On \(A_0=E_1\times E_2\) we have \(D_0^2=2\) and \(D_0\) is ample. The projections are injective on \(\Gamma\). If \(w\) is matched at good reduction, both curves have the good integral models of \cref{lem:model}. Put \(t_w=\sigma(\pi_v)\) for a uniformizer \(\pi_v\) of \(F_v\), so \(|t_w|_w=p^{-1/e_v}\). By \eqref{eq:cong} the two equations and marked sections coincide modulo \(t_w\). In particular
\begin{equation}\label{eq:red}
 \overline{\sigma P}=\overline{\tau P}\qquad(P\in G)
\end{equation}
on the common special fibre. At a matched pole we use the transported Tate identifications of \cref{sec:descent}. The retractions of the two points in each marked pair are equal.

Take \(s=m^2\) for positive integers \(m\to\infty\). Put \(c_*=0.66x\), \(r_1=\lceil s/c_*\rceil\), so \(s/r_1\to c_*\) and \(s\le c_*r_1\). The ordered pair and its matched places stay fixed.

\begin{lemma}[A multiplicity bound]\label[lemma]{lem:rig}
For any reduced irreducible curve \(T\) in \(A_0\) over an algebraic closure, put \(t=D_0\cdot T\) and \(l=\sum_{P\in\Gamma}\operatorname{mult}_P T\). Then
\begin{equation}\label{eq:sesh}
                         t\ge (1.321/x)l .
\end{equation}
\end{lemma}
\begin{proof}
Assume \(l>0\).
Let \(S\) be the stabilizer of \(T\) in \(\Gamma\). For the quotient map \(\pi:A_0\to A_0/\Gamma\), write \(D\) for the reduced image of \(T\) and \(m=\operatorname{mult}_0 D\). The map is finite \'etale of degree \(M\), and \(\pi^*D\) is the sum of the \(M/|S|\) distinct translates of \(T\). Comparing multiplicities at the origin and taking self-intersections gives
\[
 m=\frac1{|S|}\sum_{P\in\Gamma}\operatorname{mult}_P T,\qquad
 D^2=\frac{M T^2}{|S|^2}.
\]
If the normalization of \(D\) has genus at least two, adjunction on the blowup at zero gives \(D^2\ge m(m-1)+2\ge7m^2/8\). The last step is \((m-4)^2\ge0\). Here \(m\) denotes the multiplicity just in this computation. For the first inequality see also \cite[Proposition~3.1]{BF}. By the Hodge index theorem \cite[V, Theorem~1.9]{Hart},
\[
       \frac78\le\frac{D^2}{m^2}=\frac{MT^2}{l^2}
                  \le\frac{Mt^2}{2l^2}.
\]
This proves \eqref{eq:sesh} since \(\sqrt{7/4}>1.321\).

An abelian variety contains no rational curve, and any morphism from an elliptic curve is a translate of a homomorphism \cite[Corollaries~3.6 and~3.8]{Mil}. Thus in the remaining case \(D\) is elliptic, as are its inverse images up to translation. Translate \(T\) by a marked point on it to obtain an elliptic subgroup \(U\) with \(U\cap\Gamma=S\). Now \(l=|S|\). Failure of \eqref{eq:sesh} implies
\[
                    |S|>xt/1.321>2t,\qquad t<1.321x .
\]
The projections \(f:U\to E_1,\ g:U\to E_2\) are nonconstant by injectivity on \(S\). They are isogenies of degrees adding to \(t\), with \(\ker f\cap\ker g=0\).

\smallskip\noindent\emph{A matched place of good reduction.}
Take a finite extension of \(L\) over which \(U,f,g\) are defined and extend \(w\) to it. The curve \(U\) has good reduction by the isogeny invariance of good reduction, which follows from the N\'eron--Ogg--Shafarevich criterion \cite[VII, Theorem~7.2]{AEC}. Both maps extend to the abelian schemes by the N\'eron mapping property \cite[Ch.~IV]{Adv}. Pull back the line bundle of the target zero section. Its degree is constant on the fibres of this smooth proper family of curves. A constant special-fibre map would give degree zero, so both reductions remain nonconstant, with their original degrees.

Identify the two target special fibres as in \eqref{eq:red}. The \(|S|\) specializations of \(S\subseteq U[M]\) are distinct and killed by \(\bar f-\bar g\). If this difference were nonzero, it would be an isogeny. The degree parallelogram law \cite[III, Corollary~6.3]{AEC} gives
\[
 \deg(\bar f-\bar g)\le
 \deg(\bar f-\bar g)+\deg(\bar f+\bar g)
 =2\deg f+2\deg g=2t .
\]
Even an inseparable isogeny has at most its degree many geometric kernel points. This contradicts \(|S|>2t\). Hence \(\bar f=\bar g\).

The degrees are equal, hence each is \(t/2<0.67x<p\). The geometric kernels upstairs specialize injectively, and both images exhaust the common kernel downstairs by preservation of degrees and separability. More precisely, for \(x\in\ker f\) choose \(y\in\ker g\) with the same specialization. Then \(x-y\) lies in \(\ker f+\ker g\), which is killed by \((\deg f)(\deg g)\), prime to \(p\). Injectivity on this entire group forces \(x=y\). Interchanging the maps gives \(\ker f=\ker g\). But their intersection is trivial since \((f,g)\) is the inclusion of \(U\) in the product. Both are isomorphisms.

The isomorphism \(\alpha=gf^{-1}:E_1\to E_2\) reduces to the identity. For every \(P\in G\), the two \(M\)-torsion points \(\alpha(\sigma P)\) and \(\tau P\) have the same reduction by \eqref{eq:red}. Injectivity now gives equality in characteristic zero. The isomorphism carries the marked point and its double to their counterparts. By the normalization in \eqref{eq:model}, it preserves both coordinates, so the two equations and the coordinates of all marked points agree. The embeddings coincide on every generator of \(F\), a contradiction.

\smallskip\noindent\emph{A matched place at a pole.}
Use the notation of \cref{sec:descent}. The source \(U\) has potentially multiplicative reduction by isogeny invariance of potential good reduction. After finite extension its Tate parameter is \(q_U\). Write the isogenies as powers \(a,c\) with
\[
 q_U^a=q^b,\qquad q_U^c=(\gamma q)^e,\qquad
 t=ab+ce,\qquad a/b=c/e .
\]
The last equality follows from equality of valuations of \(q,\gamma q\). For \(P\in S\) the retractions of \(f(P),g(P)\) are \(b r_U(P), e r_U(P)\), where \(r_U\) denotes the source retraction. Thus \(b-e\) kills \(r_U(S)\). On the kernel of \(r_U\) in \(S\) the representatives are \(M\)-th roots of unity. Their two images are related by inertia, which fixes these roots pointwise, so \(a-c\) kills this kernel. Both groups are cyclic. If \(a\ne c\), also \(b\ne e\), and
\[
 |S|\le |(a-c)(b-e)|\le2(ab+ce)=2t ,
\]
where the last estimate uses \(a/b=c/e>0\). This is impossible. Thus \(a=c,\ b=e\). The common kernel contains \(\mu_{|a|}\), so \(|a|=1\). Then \((\gamma q/q)^b=1\) with \(|b|=t/2<0.67x<p\), contrary to \cref{lem:ratio}. This proves rigidity in both cases.
\end{proof}

\subsection{The two jet thresholds}
A nonzero section of \(\cO(sD_0)\) cannot vanish to order \(r_1\) at every point of \(\Gamma\setminus\{(O,O)\}\). Otherwise, summing \eqref{eq:sesh} over the components of its divisor with multiplicities gives
\[
  1.321(M-1)r_1\le 2sx\le1.32Mr_1,
\]
impossible for \(M>4900\). Thus the jets of total order less than \(r_1\) detect every section.

\begin{lemma}\label[lemma]{lem:surj}
For all sufficiently large \(r_1\) the evaluations of the jets of total order less than \(k=\lfloor0.87r_1\rfloor\) at the \(M-1\) marked pairs other than the origin are jointly surjective on \(H^0(A_0,\cO(sD_0))\).
\end{lemma}
\begin{proof}
Blow up \(A_0\) at the \(M-1\) points in question over an algebraic closure. Write \(\beta:Y\to A_0\) for the blowup and \(H\) for the sum of its exceptional curves. Then \(K_Y\sim H\). Consider
\[
 D'=s\beta^*D_0-(k+1)H .
\]
For large \(r_1\) this divisor is ample. In fact it has positive intersection with each exceptional curve, and with each strict transform by \eqref{eq:sesh} since \(1.32s/x>k+1\) eventually, using \(1.32\cdot0.66=0.8712>0.87\). Also
\[
 (D')^2=2s^2-(M-1)(k+1)^2>0
\]
eventually because \(2(0.66)^2>(0.87)^2\). Apply the Nakai--Moishezon criterion \cite[Theorem~1.3.1]{DEM}. Kodaira vanishing in characteristic zero \cite[Theorem~2.1.1]{DEM} gives
\[
 H^1(Y,\cO_Y(s\beta^*D_0-kH))=0 .
\]
If \(\mathcal I\) is the ideal of the \(M-1\) points, then \(\beta_*\cO_Y(-kH)=\mathcal I^k\), as is seen by taking orders at each smooth point. By the projection formula and the low-degree injection in the Leray sequence, \(H^1(A_0,\cO(sD_0)\otimes\mathcal I^k)=0\). The evaluation sequence proves surjectivity onto the jets. Since the map is defined over \(L\), the same rank holds over \(L\).
\end{proof}

\subsection{A fixed determinant and the choice of rows}
On each conjugate of \eqref{eq:model} take the functions
\[
 1,\quad z^i\ (1\le 2i\le s),\quad z^i y\ (i\ge0,\ 2i+3\le s).
\]
Their pole orders are \(0,2,3,\ldots,s\), so they form a basis of \(H^0(E_k,\cO(sO))\). Use their \(R=s^2\) external products as the initial basis. We will change this basis in \cref{sec:interp}. On the model \eqref{eq:model} put \(X=A z,\ Y=A y\), so
\begin{equation}\label{eq:monic}
 Y^2=X^3+B X^2+ACX+A^2,\qquad t_0=-X/Y .
\end{equation}
Use \(t_0\) at the origin and translate it to each marked point. At each nonzero marked pair take the Taylor coefficients of each product in the two translated parameters of bidegrees \((i,j')\) with \(i+j'<r_1\). These are ordinary power series coefficients. No factorial is included in a row. By the upper jet threshold the matrix has full column rank.

Read the rows in increasing total degree, breaking ties arbitrarily, and retain a row precisely when it increases the rank. Write \(T\) for the resulting square matrix over \(L\), and denote by \((P_l,i_l,j_l)\) the indices of its rows. Set
\begin{equation}\label{eq:orderavg}
 B_*=\frac1R\sum_{l=1}^R(i_l+j_l),\qquad
 \limsup_{r_1\to\infty} B_*/r_1\le A_*'=0.6314 .
\end{equation}
To prove the inequality put \(b=0.87,\ g=0.94\). All rows of order less than \(\lfloor b r_1\rfloor\) are retained by \cref{lem:surj}. Subtract \(g\) from each normalized order \((i_l+j_l)/r_1\). For an upper bound keep all the known negative contributions below \(b\), omit the others with negative sign, and include every available positive contribution. There are \((M-1)(j+1)\) available rows of total order \(j\). Taking Riemann sums gives
\[
 \limsup_{r_1\to\infty}\frac{B_*}{r_1}
 \le g+\frac{1-1/M}{0.66^2}
 \left(\int_0^b u(u-g)\,\dee u+\int_g^1 u(u-g)\,\dee u\right)<0.6314 .
\]
Indeed the expression in parentheses is \(b^3/3-gb^2/2+1/3-g/2+g^3/6<0\), and \(M>4900\).

The greedy choice ensures that every omitted lower-order row is in the span of earlier retained rows. If new coordinates satisfy \(z_k'=u_k t_0+O(t_0^2)\) at the origin and are translated to the marked points, the determinant in the original parameters equals the one in the new parameters times \(\prod_l u_1^{i_l}u_2^{j_l}\). Multiplying each local expansion by a power series of constant term one also preserves the determinant. Indeed each transformed row differs from its leading scalar multiple by lower total orders at that point, hence by a combination of preceding selected rows. This remains true if some evaluation points occur in several jet rows.

\section[Diagonal vanishing]{Lifting vanishing along the diagonal}\label{sec:diag}
\begin{lemma}\label[lemma]{lem:diag}
For every matched place of good reduction \(w\mid p\),
\begin{equation}\label{eq:diag}
 \log|\det T|_w\le-(J_s-R B_*)\frac{\log p}{e_v},\qquad
 J_s=\sum_{1\le k<s/2}(s^2-2sk)
 =s\left\lfloor\frac{(s-1)^2}{4}\right\rfloor .
\end{equation}
In particular \(J_s/R\ge(s-2)/4\).
\end{lemma}
\begin{proof}
Let \(B_w=\cO_{L_w}\), \(t=t_w\), and \(D=B_w/(t)\). This quotient can be nonreduced. Let \(\cX\) be the product of the two smooth proper elliptic models over \(B_w\), and let \(\cL=\cO(sD_0)\) using the two zero sections. Over \(D\) the curves are identical. Denote their diagonal by \(\Delta\subset\cX_D\) and its ideal in \(\cX\) by \(\cJ\). Each of the marked pairs of sections pulls \(\cJ\) back into \((t)\).

\smallskip\noindent\emph{Dimensions over the residue field.}
On the geometric special fibre, write \(E_*\) for the common curve. For \(0\le k<s/2\),
\begin{equation}\label{eq:rr}
 H^i(E_*^2,\cL(-k\Delta))=0\ (i>0),\qquad
 h^0(E_*^2,\cL(-k\Delta))=s^2-2sk .
\end{equation}
Indeed the degree-four isogeny \((P,Q)\mapsto(P+Q,P-Q)\) pulls back \(\cL(-k\Delta)\) to an external product of degrees \(2s,2s-4k\). To see this directly, the inverse image of \(D_0\) is the sum of the diagonal and the graph of negation. This sum is linearly equivalent to \(2D_0\), as seen from the divisor of \(z(P)-z(Q)\). The inverse image of the diagonal is given by \(2Q=O\), and the sum of the four two-torsion points as a divisor on the second curve is linearly equivalent to \(4[O]\). Both degrees are positive. K\"unneth gives vanishing upstairs. By the projection formula, one fourth of the trace splits pullback since \(p>2\) \cite[Tags 0BED and 0BVH]{Stacks}. Riemann--Roch on the abelian surface \cite[Theorem~13.3(b)]{Mil} gives the dimension, using \(D_0^2=2,\ D_0\cdot\Delta=2,\ \Delta^2=0\). The formulas descend to the residue field. Filtering \(D\) by powers of the maximal ideal shows that every section on the special fibre lifts to \(\cL_D(-k\Delta)\) and the latter has vanishing \(H^1\). Each successive quotient is a copy of the special-fibre line bundle.

\smallskip\noindent\emph{Lifts over the valuation ring.}
For \(k\ge1\) there is an exact sequence
\begin{equation}\label{eq:liftseq}
 0\longrightarrow\cL\cJ^{k-1}\xrightarrow{\ \cdot t\ }
 \cL\cJ^k\longrightarrow\cL_D(-k\Delta)\longrightarrow0 ,
\end{equation}
where the last sheaf is viewed on \(\cX\). Locally write \(\cJ=(t,u)\) where \(u\) modulo \(t\) cuts out the relative Cartier divisor \(\Delta\). If \(u^k b\) is divisible by \(t\), then \(b\) is divisible by \(t\). Thus \(\cJ^k\cap(t)=t\cJ^{k-1}\), proving exactness. The case \(k=0\) of \eqref{eq:rr} gives \(H^1(\cX,\cL)=0\) by the sequence for multiplication by a uniformizer of \(B_w\), properness and Nakayama's lemma. Induction using \eqref{eq:liftseq} now gives \(H^1(\cX,\cL\cJ^k)=0\) for every \(k<s/2\) and surjectivity on sections to the last term. In particular every section vanishing to order \(k\) on the special-fibre diagonal lifts to \(H^0(\cX,\cL\cJ^k)\).

\smallskip\noindent\emph{Evaluation.}
On the special fibre choose a basis adapted to the descending filtration by the spaces in \eqref{eq:rr}, stopping at the largest \(k<s/2\). Lift each basis vector at the largest level to which it belongs. The initial product basis is integral and reduces to a basis, since its pole orders on the two smooth curves are unchanged. Both bases are bases over \(B_w\) by Nakayama's lemma and generic independence. Thus the change of basis has unit determinant. The nonzero marked points reduce away from \(O\), so the affine trivializations of the line bundles are integral there. On the formal neighborhood of a marked pair, the ideal \(\cJ\) maps into \((t,T_1,T_2)\), where \(T_1,T_2\) are the two translated integral parameters from \eqref{eq:monic}. Hence a column lifted at level \(k\) has entry in row \(l\) divisible by \(t^{\max(0,k-i_l-j_l)}\). In a determinant term each column and each row occurs once. Adding all the column levels counts the dimensions in \eqref{eq:rr} for \(1\le k<s/2\), while the total possible loss from the rows is \(RB_*\). This proves \eqref{eq:diag}. Summing the arithmetic progression separately for even and odd \(s\) gives the formula and the lower bound for \(J_s/R\).
\end{proof}

\section[Multiplication and interpolation]{A basis obtained from multiplication}\label{sec:interp}
The initial basis is useful on a good integral model. For the global product formula we now make one change of basis over a number field. Its advantage is that the bound for a normalized column stays bounded as \(s\) increases, with the two curves fixed.

\subsection{The global basis}
On either curve, still with \(s=m^2\), take a nonzero function \(f_T\) for each \(T\in E_k[m]\) with
\[
              \operatorname{div}(f_T)=[m]^*[T]-s[O].
\]
The group sum of a fibre over \(T\) is \(mT=O\), since the sum of \(E_k[m]\) is zero. This proves existence. The ratios \(f_T/f_O\) are eigenfunctions under translation by \(E_k[m]\), because their divisors are invariant. Two equal characters would give a ratio descending through \([m]\) to a function of divisor \([T]-[T']\), impossible for distinct points. Thus these \(s\) functions form a basis. Enlarge \(L\) to a number field \(L_m\) of definition of the two bases, and use the weights of \(L_m\) for all sums at this \(m\). A place above a matched place inherits that designation, so \(W_g,W_m\) do not change.

\begin{lemma}\label[lemma]{lem:column}
With the curve index suppressed, there are constants \(c_{T,w}\) satisfying
\begin{equation}\label{eq:column}
 \log|f_T(P)|_w=s\ell_w(P)-\ell_w([m]P-T)+c_{T,w},\qquad
 \sum_w\eta_w c_{T,w}=0 .
\end{equation}
The local identity holds away from the divisor and persists over finite extensions.
\end{lemma}
\begin{proof}
By the divisor identity the difference of the two sides without the constant extends to a continuous function \(F(P)\). Here is a verification independent of reduction type. For \(B\) with \([m]B\ne O\), the two rational functions of \(P\)
\[
 \frac{f_T(P+B)f_T(P-B)}{f_T(P)^2},
 \qquad \frac{X([m]P-T)-X([m]B)}{(X(P)-X(B))^s}
\]
have the same divisor. The local height parallelogram law \cite[Ch.~VI]{Adv} therefore makes \(F(P+B)+F(P-B)-2F(P)\) constant in \(P\). On the compact group of points over any finite local extension containing \(P,B\), the sequence \(F(P+nB)\) is bounded. A bounded sequence with constant second differences is constant. This proves translation invariance, first for these \(B\) and then for all \(B\) by continuity. Evaluating at a torsion point outside the divisor after a finite global extension and applying \eqref{eq:nt} and the product formula proves the sum identity. Only finitely many constants are nonzero.
\end{proof}

Use the external products of these two bases in the jet determinant, denoted henceforth by \(T'\). The greedy row selection is unchanged by an invertible column operation. For a column on one factor subtract \(c_{T,w}\) from its logarithmic norm and for a row at \(P\) subtract \(s\ell_w(P)\). These are real adjustments to norms, requiring no choice of local scalars. By \eqref{eq:column} each normalized entry has logarithm at most \(h_{k,w}/24\) at every finite place, since \(B_2\ge-1/12\). At infinity the bound is \(-\inf\ell_{k,w}\), finite and independent of \(m\) by compactness and the singularity at the origin. Here \(h_{k,w}=\log^+|j(E_k)|_w\).

\subsection{The good places}
At a matched good place, the change from the initial basis to these columns has determinant of log norm at most \(\sum_T c_{T,w}\) on each factor. Indeed for a linear combination of the initial functions the maximum coefficient norm is attained as the value norm at some point reducing away from \(O\), after unramified extension if necessary. Divide by a largest coefficient and choose a residue point off the zeros and poles of the nonzero reduction, then lift by smoothness. At this point \(\ell_w(P)=0\), so \eqref{eq:column} bounds every coefficient of \(f_T\) by \(\exp(c_{T,w})\). The ultrametric determinant inequality proves the assertion. On the product each change determinant occurs to the power \(s\). Thus \cref{lem:diag} survives without loss after the column adjustments, even if the residue characteristic divides \(m\).

\subsection{A gain at the poles}
At a matched pole put \(h_0=h_{1,w}=h_{2,w}>0\). Write \(\|a\|\) for the distance to \(\Z\). For each factor choose \(\gamma_j\in E_k[s]\) of retraction \(j/s\), \(0\le j<s\), over a finite extension. Take a function \(F_j\) of divisor \(s[\gamma_j]-s[O]\). By the same second-difference argument, now with a translated height multiplied by \(s\),
\[
 \log|F_j(P)|_w-s\ell_w(P)=-s\ell_w(P-\gamma_j)+c_j
 \le c_j+\frac{s h_0}{24}
       -\frac{s h_0}{2}\|r(P)-1/2-j/s\|^2 .
\]
Equality holds at \(r(P)=1/2+j/s\) because the retraction of \(P-\gamma_j\) is nonzero. At that value every other column is strictly below its own maximum. Consequently, for any coefficients \(a_j\),
\[
 \sup_{P\ne O}\left|\sum_j a_j F_j(P)\right|_w\exp(-s\ell_w(P))
              =\max_j |a_j|_w\exp(c_j+s h_0/24).
\]
For the reverse inequality evaluate at the maximum point of any maximizing summand, using the ultrametric inequality. The supremum may be taken over finite extensions. This proves at once that the \(F_j\) form a basis.

Write \(f_T=\sum_j a_{jT}F_j\). The last equality and \eqref{eq:column} give
\[
 \log|a_{jT}|_w+c_j+s h_0/24\le c_{T,w}+h_0/24 .
\]
Thus the change to the global basis costs at most \(h_0/24\) per column on one factor after subtracting the indicated constants and the local maxima. On the product, use the two changes of basis and \(\det(A\otimes B)=(\det A)^s(\det B)^s\). When both points in each row have the same retraction, the product column \(j,k\) saves at least \(s h_0\|(j-k)/s\|^2/4\) from its maximum, by the triangle inequality on the circle. Every determinant term uses each column once. Since
\(\frac1s\sum_{j=0}^{s-1}\|j/s\|^2\ge(1-s^{-2})/12\)
by summing squares, the normalized ordinary value determinant has logarithm per row at most
\begin{equation}\label{eq:tategain}
             h_0/12-(s-1/s)h_0/48 .
\end{equation}
This argument bounds the determinant in a single global basis at every place.

\section[Cost of jets]{The determinant of the jet rows}\label{sec:jets}
Fix \(m\) and the ordered pair of \cref{sec:rig}. Let \(\chi_w\) equal one at an infinite place and zero at a finite place. For each \(l\) write \(Q_{1,l}=\sigma P_l,\ Q_{2,l}=\tau P_l\). Let \(\Delta_k\) be the global equation discriminants of the monic models \eqref{eq:monic} on \(E_k\). At each place choose a local parameter \(Z_k\) at the origin, with
\(Z_k=u_{k,w}t_0+O(t_0^2)\) in the respective conjugate coordinates. We will have
\begin{equation}\label{eq:u}
 \log|u_{k,w}|_w\le
 \tfrac1{12}\bigl(\log|\Delta_k|_w+h_{k,w}\bigr)+0.65\chi_w .
\end{equation}

\subsection{Finite places}
After finite extension choose a minimal model with good or split multiplicative reduction and use its formal parameter \(Z_k=-X'/Y'\). The minimal discriminant \(\Delta'\) satisfies \(\log|\Delta'|_w=-h_{k,w}\). The change of variables \(X=u^2 X'+r_0,\ Y=u^3Y'+\cdots\) has \(\Delta_k=u^{12}\Delta'\) and \(Z_k=u t_0+O(t_0^2)\), giving \eqref{eq:u}. At a matched good place we use the original good monic models, so \(u_{k,w}=1\).

Fix one curve and a nonzero marked point \(Q\). For a displacement \(\mathcal D\) in its formal group with parameter \(Z\), use the analytic factor
\[
 b_Q(Z)=
 \begin{cases}
 1-Z/Z(-Q),& Q\text{ reduces to }O,\\
 1,&\text{otherwise}.
 \end{cases}
\]
For each basis function \(f\), \(b_Q(Z)^s f(Q+\mathcal D)\) is analytic on \(|Z|<1\). Indeed the factor cancels the only possible pole, of order at most \(s\), at \(\mathcal D=-Q\). On this disk away from that point,
\begin{equation}\label{eq:discweight}
 \ell_w(Q+\mathcal D)+\log|b_Q(Z)|_w=\ell_w(Q).
\end{equation}
If \(Q\) is in the formal group, the formal group law gives
\(|Z(Q+\mathcal D)|=|Z(\mathcal D)-Z(-Q)|\), since the quotient is a unit power series. This proves the identity by the intersection formula. Otherwise the intersection term stays zero. The retraction at a Tate place is constant on every translate of the formal group, so the Bernoulli part is unchanged in both cases. These facts follow equally from the multiplicative description of the formal neighborhood of one on a Tate curve.

\subsection{Infinite places}
Take the complex uniformizing coordinate \(Z\) for periods \(1,\tau\) in the standard fundamental domain and \(b=\Im\tau\). The Weierstrass model with \(X'=\wp(Z),\,Y'=\wp'(Z)/2\) has formal parameter \(Z+O(Z^2)\) and discriminant
\[
 \Delta'=(2\pi)^{12}q\prod_{m\ge1}(1-q^m)^{24},\qquad q=\exp(2\pi i\tau).
\]
Since \(|q|\le\ee^{-\pi\sqrt3}\), the factor multiplying \(q\) has absolute value greater than one, for instance by \(\prod(1-|q|^m)\ge1-|q|/(1-|q|)\). Thus \(-\log|\Delta'|\le h_{k,w}+\log2080\) by \cite[Proposition~2.1]{BLP}. The same discriminant transformation proves \eqref{eq:u} since \(\log2080/12<0.65\).

For a lift \(z\) of \(Q\), write \(y=\Im z\). Let \(\vartheta_1\) denote the odd theta function with zeros at \(\Z+\tau\Z\), using period-one coordinates. The product formula in \cite[(10)]{BP} gives
\(\ell_w(z)=-\log|\vartheta_1(z)|+\pi(\Im z)^2/b+\mathrm{const}\).
Equivalently one may use the product
\(\ee^{-\pi i z}(1-\ee^{2\pi i z})\prod_{m\ge1}(1-q^m\ee^{2\pi i z})(1-q^m\ee^{-2\pi i z})\)
as \(\vartheta_1\). The factor
\[
 b_Q(Z)=\frac{\vartheta_1(z+Z)}{\vartheta_1(z)}
 \exp\left(\frac{2\pi i y Z}{b}+\frac{\pi Z^2}{2b}\right)
\]
satisfies \(b_Q(0)=1\), cancels poles after taking its \(s\)-th power, and gives
\[
 \ell_w(z+Z)+\log|b_Q(Z)|=\ell_w(z)+\frac{\pi|Z|^2}{2b}.
\]

\subsection{Extracting the coefficients}
Give each row two independent displacement variables in the local coordinates above, even for repeated \(P_l\). Form the ordinary value determinant at the displaced pairs and multiply each row by both factors \(b_{Q_{k,l}}^s\). The result is analytic in all variables. By multilinearity, taking the coefficient of \(\prod_l Z_{1,l}^{i_l}Z_{2,l}^{j_l}\) gives precisely the determinant of the corresponding normalized jets. By the greedy change of basis in \cref{sec:rig}, multiplying this coefficient by \(\prod_l u_{1,w}^{i_l}u_{2,w}^{j_l}\) recovers \(\det T'\).

For the two sets of column constants of \eqref{eq:column}, put
\[
 C_w=s\sum_{k=1}^2\sum_{T\in E_k[m]}c_{k,T,w},\qquad
 C_\infty=\max_{k,w\mid\infty}\max\{0,-\inf\ell_{k,w}\}.
\]
The second number is independent of \(m\), since only the original complex embeddings of two fixed curves occur. Set
\[
 \mathcal T_w=\log|\det T'|_w-C_w-
 \sum_{l=1}^R\left[
 s\ell_{1,w}(Q_{1,l})+s\ell_{2,w}(Q_{2,l})
 +i_l\log|u_{1,w}|_w+j_l\log|u_{2,w}|_w\right].
\]

At finite places \eqref{eq:discweight} and \eqref{eq:column} bound the adjusted logarithm of each entry by \((h_{1,w}+h_{2,w})/24\). At a matched pole, \eqref{eq:tategain} applies on the whole polydisk, since displacement in the formal group preserves the common retraction. Bounds at zeros of the analytic factors follow by continuity. On any smaller closed polydisk with radii in the value group, the Gauss norm is the supremum after allowing finite extensions. Letting the radii increase to one gives the same bound for the coefficient. At a matched good place apply \cref{lem:diag} directly and then the integral estimate in \cref{sec:interp}. Both center heights and scaling logarithms vanish there.

At infinity take radius \(1/x\) in each variable. The two quadratic terms cost at most \(4s/x^2\) per row since \(b\ge\sqrt3/2\). The normalized entries before this cost have log norm at most \(2C_\infty\). Hadamard's inequality adds \(\frac12\log R=\log s\) per row, and Cauchy's estimate adds at most \(RB_*\log x\) in total. We obtain
\begin{equation}\label{eq:jetlocal}
 \frac{\mathcal T_w}{R}\le
 \frac{h_{1,w}+h_{2,w}}{24}
 +\chi_w\left(2C_\infty+\log s+B_*\log x+\frac{4s}{x^2}\right)-G_w ,
\end{equation}
where the savings are
\[
 G_w=\begin{cases}
 (J_s/R-B_*)\log p/e_v,& w\text{ matched, good reduction},\\
 (s-1/s)h_v/48,& w\text{ matched, a pole},\\
 0,&\text{otherwise}.
 \end{cases}
\]

\section[The final constant]{Global summation and the final constant}\label{sec:finish}
\begin{proposition}\label[proposition]{prop:upper}
In the notation of \cref{sec:ram},
\begin{equation}\label{eq:combined}
 \frac{D_g+D_m/12}{h_j}\le
 \frac{d-1}{0.165x-A_*'}
 \left(\frac{A_*'}{12}+
       \frac{A_*'(0.65+\log x)+2.64/x}{h_j}\right),\quad A_*'=0.6314 .
\end{equation}
\end{proposition}
\begin{proof}

Fix one ordered pair with a matched place. Sum \eqref{eq:jetlocal} with weights \(\eta_w\). The logarithms of \(\det T'\) sum to zero by the product formula and the \(C_w\) sum to zero by \eqref{eq:column}. Each marked point has height zero. By \eqref{eq:u} and the product formula for \(\Delta_k\), the sum of each scaling logarithm is at most \(h_j/12+0.65\). Consequently
\begin{equation}\label{eq:jetsum}
\begin{aligned}
 \left(\frac{J_s}{R}-B_*\right)W_g+\frac{s-1/s}{48}W_m
 &\le \frac{h_j}{12}+2C_\infty+\log s\\
 &\quad+B_*\left(\frac{h_j}{12}+0.65+\log x\right)+\frac{4s}{x^2}.
\end{aligned}
\end{equation}
Divide by \(r_1\) and let \(m\to\infty\). The ordered pair and \(W_g,W_m\) are fixed. By \eqref{eq:orderavg}, \(s/r_1\to c_*\) and \(J_s/(Rr_1)\to c_*/4\), so
\[
 \left(\frac{c_*}{4}-A_*'\right)W_g+\frac{c_*}{48}W_m
 \le A_*'\left(\frac{h_j}{12}+0.65+\log x\right)+\frac{4c_*}{x^2}.
\]
This follows directly by taking the upper limit after moving \(B_* W_g\) to the right. The left side dominates \((c_*/4-A_*')(W_g+W_m/12)\). This also bounds the pairs with neither type of matched place, for which both sums vanish. Now \eqref{eq:count} yields \eqref{eq:combined}.
\end{proof}

\begin{proof}[Proof of the uniform bound in \cref{thm:main}]
For the counterexample of smallest degree put \(H=0.69x^3/d\) if \(d=10,11\), and \(H=0.56x^3/d\) otherwise. We have \(h_j>H\) by \cref{prop:h}. Let \(U\) denote the right side of \eqref{eq:combined} with \(h_j\) replaced by \(H\), and put
\[
 V=\frac{(1.34x+2d)\log2+\log6+2\log x}{H},\quad
 W=\frac{3.015d^2}{(d-1)x^2},\quad
 Y=\frac{5.19d}{x^2},\quad Z=\frac{40}{H}.
\]
For \(d=10,\ x<79\) replace \((1.34x+2d)\log2\) in \(V\) by \(42+7.84\), using \eqref{eq:bad}. By \eqref{eq:strong}, \eqref{eq:bad}, \eqref{eq:poles} and \eqref{eq:combined},
\[
 \frac{\cE+1.5\hinf+40}{h_j}< U+V+W+Y+Z .
\]
The table gives upper bounds in units of \(10^{-5}\).
\[
\begin{array}{lrrrrrr}
 \toprule
 \text{Range} & U & V & W & Y & Z & \text{Sum}\\
 \midrule
 d=10,\ x<79    &4348&255&684&1060&170&6517\\
 d=10,\ x\ge79  &3825&288&537&832&118&5600\\
 d=11           &4368&340&616&963&140&6427\\
 d=12           &4385&381&560&883&145&6354\\
 d\ge13         &4565&350&513&815&124&6367\\
 \bottomrule
\end{array}
\]
Here are details to reproduce the bounds. For fixed \(d\) each term decreases in \(x\) within its row, since \((\log x)/x^3\) decreases there. Use \(x=70,79,77,84\) in the first four rows. In the last row put \(x=7d\) and majorize the prefactor \((d-1)/(1.155d-0.6314)\) in \(U\) by \(1/1.155\). The resulting five bounds decrease with \(d\ge13\), so use \(d=13\). For rational upper rounding, write each argument of a logarithm as \(2^j u\) with \(1\le u<2\). Apply the series following \eqref{eq:lower} to \(2\) and \(u\) through index \(12\), with tail at most \(2(1/3)^{27}/(27(1-1/9))\) for each logarithm.

We conclude from \cref{prop:spec} that
\[
 0.0655<\frac{\cE+1.5\hinf+40}{h_j}<0.0652 .
\]
This contradiction proves \(\#E(K)_{\tor}\le49d^2\) in every degree.
\end{proof}

\section*{Methodology and verification}
OpenAI ChatGPT and Codex were used to develop the mathematical arguments, search the literature, prepare the text and run numerical checks. The companion file \texttt{checks.py} uses rational intervals for logarithms to verify the numerical table and selected inequalities for \cref{thm:main}. It does not verify the geometric arguments or the external theorems. No formal verification of this paper is claimed.

\end{document}